\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Ind-coherent localization and polarized reconstruction}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Ind-coherent Localization and Polarized Reconstruction of Categorical Resolutions},
  pdfkeywords={Ind-coherent sheaves, Verdier localization, categorical resolutions, Koszul complexes, spherical twists}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Db}{D^b_{\mathrm{coh}}}
\newcommand{\Dqc}{D_{\mathrm{qc}}}
\newcommand{\Coh}{\operatorname{Coh}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\NP}{\operatorname{NP}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cx}{\operatorname{cx}}
\newcommand{\thick}{\operatorname{thick}}
\newcommand{\ind}{\operatorname{Ind}}

\newcommand{\HH}{\operatorname{HH}}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\OO}{\mathcal O}
\newcommand{\kk}{\kappa}

\newcommand{\CC}{\mathbb C}

\newcommand{\ZZ}{\mathbb Z}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\allowdisplaybreaks[2]
\begin{document}
\title{Ind-coherent Localization and Polarized Reconstruction of Categorical Resolutions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{15 December 2026}
\maketitle
\begin{abstract}
Let $Y$ be a nonempty projective scheme over a field of characteristic zero. For any enhanced fully faithful embedding of $\Perf(Y)$ into a smooth proper category $\B$, we prove that coherent restriction induces a localization onto $\operatorname{IndCoh}(Y)$ after ind-completion. A uniform cohomological bound from the smooth diagonal is the key step. We describe the additional kernel and $K$-theoretic conditions for localization on bounded categories.

For a prescribed autoequivalence, we reconstruct the polarized category from the ordinary orbit algebra of a split-generator under purity and central finiteness hypotheses. Under normal Gorenstein and Calabi--Yau assumptions the resulting algebra sheaf is a noncommutative crepant resolution. A single Koszul complex tests central finiteness under purity. We also give a sufficient criterion using purity in finitely many weights and a separate test for descent of a graded action. On a nodal K3 resolution, even powers of a spherical twist preserve the full degree-zero algebra of natural transformations and give no negative-degree classes, yet descent fails. We compute the obstruction and the highest nonzero twisted degree.
\end{abstract}


\section{Introduction}
\label{sec:intro}
Let $i:\Perf(Y)\hookrightarrow\B$ be an enhanced fully faithful functor from the perfect complexes of a nonempty projective scheme over a field of characteristic zero to a smooth proper category. A geometric model is the pullback along a resolution $f:Z\to Y$ with $Rf_*\OO_Z\simeq\OO_Y$. We ask which properties of this model follow from $i$ alone and what additional data recover the action of a prescribed ample line bundle.

Properness represents the restriction of the Yoneda module of $K\in\B$ by an object $pK\in\Db(Y)$. Thus $pi(E)\simeq E$ for perfect $E$, but $pK$ can fail to be perfect. This distinction leads to two different targets for continuous restriction, $\Dqc(Y)$ and $\operatorname{IndCoh}(Y)$. Theorem~A identifies the second as a quotient and isolates the remaining problem on compact objects. Theorem~B gives conditions on the orbit of a generator that recover a sheaf of algebras and solve the bounded quotient problem. Theorem~C shows why the orbit of the structure sheaf, even supplemented by all degree-zero derived natural transformations, cannot by itself recover the polarization.

\subsection{Localization for a given categorical resolution}
Categorical resolutions were developed by Kuznetsov \cite{Kuznetsov} and Kuznetsov--Lunts \cite{KL}. In particular, by Orlov's embedding theorem \cite[Corollary 4.16]{OrlovGluing}, perfect complexes on a proper scheme in characteristic zero admit a fully faithful enhanced embedding into perfect complexes on a smooth projective scheme. The existence of an embedding is distinct from the localization properties of a specified embedding. Efimov \cite{Efimov} proves quotient-presentation theorems and, more specifically, proves that geometric pushforward with $Rf_*\OO_Z\simeq\OO_Y$ is a homological epimorphism (Proposition 8.12, with empty nonrational locus; see also \cite[Example 6.3]{KS}). Kawamata \cite[Lemma 7.4]{Kawamata} proves retract density in the projective birational case; Mauri--Shinder \cite[Theorem 1.2]{MS} prove a geometric generation theorem without taking direct summands. See also Lank \cite{Lank} for generation bounds under pushforward. The small-category localization question is the Bondal--Orlov conjecture \cite{BO,MS}; Shen--Sun \cite{SS} treat threefolds. Our question is whether the given enhanced embedding itself yields a homological epimorphism, without assuming that it is induced by a geometric morphism. We do not claim the geometric special case or the general compact localization theorem as new.

\paragraph{Theorem A (Theorem~\ref{thm:autoind}, Corollaries~\ref{cor:retractdensity} and~\ref{cor:dgidentity}, Theorems~\ref{thm:compactreduction} and~\ref{thm:compactlift}).}
Let $Y$ be nonempty and projective over a field of characteristic zero and $i:\Perf(Y)\hookrightarrow\B$ enhanced fully faithful, with $\B$ smooth and proper. Write $F=\ind(p)$, and let $\operatorname{Loc}$ denote localizing generation. Then:
\begin{enumerate}
\item $F:\ind(\B)\to\operatorname{IndCoh}(Y)$ has a continuous fully faithful right adjoint $J$. Thus $F$ is a localization.
\item Every object of $\Db(Y)$ is a retract of $pK$ for some $K\in\B$, and $\operatorname{Rdim}\Db(Y)\leq\operatorname{Rdim}\B$.
\item For a split-generator $G$ of $\B$, set $P=pG$, $A=\RHom_{\B}(G,G)$ and $C=\RHom_Y(P,P)$. The derived multiplication $C\otimes_A^{\mathbf L}C\to C$ is a quasi-isomorphism. The compact-kernel condition is equivalent to
\[
 \operatorname{fib}(G\to JFG)\in\operatorname{Loc}(\ker p).
\]
Under this condition the idempotent completion of $\B/\ker p$ is equivalent to $\Db(Y)$. The quotient itself is equivalent to $\Db(Y)$ if and only if, in addition, $K_0(\B)\to G_0(Y)$ is surjective.
\item For $M\in\Db(Y)$, the canonical lift $JM$ is compact if and only if its dual $\mathbb D_Y M$ with respect to a dualizing complex is perfect. For Gorenstein $Y$ of pure dimension this is equivalent to $M$ being perfect.
\end{enumerate}

The proof of (1) uses a uniform lower cohomological bound supplied by the smooth diagonal of $\B$. Parts (2)--(4) apply established Morita, compact localization and homological finiteness results to this setting; see in particular \cite[Propositions 5.4 and 6.1]{KS}. Perfect objects detect the counit after applying $\operatorname{IndCoh}(Y)\to\Dqc(Y)$; the uniform bound allows one to use bounded-below conservativity and then continuity. The compact-kernel statement is kept separate: a homological epimorphism is not by itself a Verdier localization of compact objects. In particular our result is not a proof of the full Bondal--Orlov localization conjecture for arbitrary resolutions. For the bounded problem we also give a direct criterion using a compatible bounded t-structure, including a one-tilt construction. A remaining question, even in the geometrically motivated Calabi--Yau setting, is whether the kernel of $F$ is generated by objects compact in its source.

\subsection{Reconstructing a polarized category}
Suppose $H$ is an ample line bundle on $Y$, $T$ an enhanced autoequivalence of $\B$, and $L=i(\OO_Y)$ satisfies the prescribed ample-orbit comparison $T^m L\simeq i(H^m)$, compatibly with translations and multiplication of sections in the directed orbit. Knowing this orbit is substantially weaker than knowing an action of $\Perf(Y)$ on the whole category with $H$ acting by $T$. We develop two sufficient conditions for such reconstruction, starting from the viewpoint of relative Morita theory and the ample-sequence techniques of Artin--Zhang and Polishchuk \cite{AZ,PolishchukProj}.

\paragraph{Theorem B (Theorems~\ref{thm:nccr}, \ref{thm:tailnccr} and Corollary~\ref{cor:tailequivcriteria}).}
Assume in addition that $Y$ is geometrically integral, normal, Gorenstein of dimension $n$, with trivial canonical bundle, and that $\B$ is indecomposable $n$-Calabi--Yau. Fix a split-generator $G$ containing $L$ as a direct summand. Allow replacing $(H,T)$ by $(H^d,T^d)$ for a common positive integer $d$, using the induced orbit comparison. The existence of a positive regrading satisfying (1) is equivalent to the existence of one satisfying (2). Both conditions then hold after a common further regrading.
\begin{enumerate}
\item A coherent $\Perf(Y)$-action extending $i$, with $H\cdot(-)\simeq T$, and $\Hom_{\B}(G,T^mG[q])=0$ for $q>0$ and $m\gg0$.
\item Eventual vanishing $\Hom_{\B}(G,T^mG[q])=0$ for $q\ne0$ and $m\gg0$, together with a unital central graded map from the section ring to the ordinary matrix orbit algebra $\bigoplus_{m\geq0}\Hom_{\B}(G,T^mG)$, making that algebra a finite module and identifying its section corner with the prescribed ring.
\end{enumerate}
In both conditions the threshold for $m$ is uniform in the indicated cohomological degrees. Either set of data reconstructs a coherent algebra $\mathscr A=\mathcal End_Y(M)$, locally a noncommutative crepant resolution, where $M$ is reflexive maximal Cohen--Macaulay and has $\OO_Y$ as a summand. For the associated idempotent $e$ the reconstruction identifies
\[
 \B\simeq\Db(Y,\mathscr A),\qquad p(N)=Ne,\qquad
 \B/\ker p\simeq\Db(Y).
\]
The exceptional quotient algebra $\mathscr A/\mathscr A e\mathscr A$ has support exactly $\Sing(Y)$.

Minamoto's theory of ample two-sided tilting complexes \cite{Minamoto,MinamotoReport} also connects purity of positive powers to derived reconstruction. His starting algebra has finite global dimension and is finite-dimensional over the field. Here the endomorphism algebra of the generator may have higher cohomology. Indeed, for $n>0$, Serre duality gives $\Hom_{\B}(G,G[n])\simeq\operatorname{End}_{\B}(G)^\vee\ne0$. Our central finiteness assumption places the reconstructed algebra over a specified commutative base. For a different approach to polarized reconstruction via spectra of triangulated categories, see Ito \cite{Ito}.

The first route uses relative Morita theory and the NCCR criterion of Van den Bergh \cite{VdB}. The second route, in the spirit of ample-sequence and graded reconstruction \cite{BORecon,AZ,PolishchukProj}, begins with an enhanced triangulated category rather than an abelian category with an ample sequence. It does not assume either a bounded heart or a coherent action. It first constructs an enhanced equivalence by restriction to a directed ample orbit and graded sheafification; tensoring by the polarization on the resulting category then transports back to $T$. In the first route the Calabi--Yau duality removes the need for negative-degree vanishing. The hypotheses of the two routes cannot be replaced by the orbit algebra of the single object $L$.

\paragraph{Finite tests (Theorems~\ref{thm:finitekoszul}, \ref{thm:descentkoszul}, \ref{thm:finitewindowpositive}).}
Choose $r$ basepoint-free linear parameters for a standard graded polarization ring. Subject to positive-weight purity and centrality, module-finiteness of the orbit algebra is equivalent to vanishing of one Koszul object, and to exactness of a finite complex involving weights $1,\ldots,r+1$. For the sufficient direction, Proposition~\ref{prop:finitepure} reduces purity to these same weights and centrality to finitely many commutators once the graded map is given. Example~\ref{ex:kummer} computes the maps on a Kummer surface. In a different route, multiplicative and equivariant degree-zero natural transformations, together with negative-degree vanishing, lift to an action of graded perfect complexes. This action descends to $\Perf(Y)$ if and only if one Koszul endofunctor vanishes. Once descent holds, positive-degree vanishing in $r$ consecutive weights propagates to all subsequent weights. One may take $r=n+1$, giving respectively five and four weights in dimension three. These finite tests replace specific asymptotic hypotheses. In dimension three the five-weight test alone leaves open negative-degree vanishing in higher weights, which is needed for the orbit reconstruction. The descent test takes place in the enhanced category and is not a test of the dimensions of the degree-zero groups alone.

\subsection{A counterexample to degree-zero descent}
The positive results raise a natural question: does a correct full degree-zero algebra of natural transformations, rather than just the section orbit, suffice to descend? The following example gives a negative answer even with an additional vanishing condition.

\paragraph{Theorem C (Proposition~\ref{prop:invisible} and Theorem~\ref{thm:strongtwist}).}
Over $\CC$, let $f:Z\to Y$ be the minimal resolution of a nodal projective K3 surface, $S=\OO_C(-1)$ the spherical sheaf of an exceptional $(-2)$-curve, $A=f^*H$ for a sufficiently ample $H$ on $Y$, and $L=\OO_Z$. For $\ell\geq1$, put $T=(-\otimes A)\circ T_S^{2\ell}$. Then $T$ agrees with tensoring by $A$ on $Lf^*\Perf(Y)$ and on rational Mukai cohomology. For every $m\geq0$, put $D_m^q=\Hom_{\operatorname{Fun}(\Perf(Z),\Perf(Z))}(\operatorname{Id},T^m[q])$. We have
\[
 D_m^q=0\ (q<0),\qquad D_m^0\xrightarrow{\ \mathrm{ev}_L\ }H^0(Y,H^m)\quad\text{is an isomorphism}.
\]
Nevertheless the corresponding Koszul endofunctor $Q$ on $r$ basepoint-free sections satisfies
\[
 Q(S)\simeq\bigoplus_{a=0}^r S[(2\ell+1)a]^{\oplus\binom{r}{a}}\ne0.
\]
No compatible polarized action exists, even after positive regrading. Moreover for $2\ell m\geq3$ the top nonvanishing natural-transformation degree is $2\ell m+2$, where the group is one-dimensional.

Already $\ell=1$ (the square of a spherical twist) exhibits the obstruction. The example exploits cohomologically invisible even powers of a spherical twist \cite{ST}. The obstruction is an actual enhanced kernel, not a failure of the Hilbert function. It shows why a uniform bound on the full twisted spectrum and the finite Koszul descent test address different information from the ordinary degree-zero ring.

\subsection{Scope and organization}
The intrinsic mirror construction of Bai--Haney \cite{BH} motivates the prescribed embedding and polarized orbit. To specify the application, write
\begin{equation}\label{eq:embedding}
 Y_\phi=\Proj R_\phi,\qquad i:\Perf(Y_\phi)\hookrightarrow\B,
 \qquad i(H^m)\simeq\phi^m(L),
\end{equation}
where $R_\phi$ is the graded fixed-point Floer algebra in their setting, $L$ the tropical section and $\phi$ the monodromy (after the permitted regrading and coefficient changes). We use this embedding as an input under its stated hypotheses; the existence of a compatible smooth proper compact enhancement, a full closed--open comparison, and the finite tests in that enhancement are additional issues. The paper proves categorical statements, not a new unconditional compact HMS equivalence.

Section~\ref{sec:indcoh} proves automatic localization and separates the two kernels. Section~\ref{sec:loc} gives bounded localization criteria. Section~\ref{sec:gen} discusses singularity detection and weak crepancy. Sections~\ref{sec:nccr}--\ref{sec:koszul} establish the reconstruction and finite tests. Section~\ref{sec:graph} treats the descent obstruction. Section~\ref{sec:rigid} discusses recognition of geometric contractions and the threefold realization of a reconstructed NCCR. The final section collects the application to intrinsic HMS.

In the threefold application, Van den Bergh supplies the local existence and derived-equivalence theorem. The distinguished summand gives a global normalized family that identifies the corner functor with geometric pushforward.

\section{Automatic ind-coherent localization}\label{sec:indcoh}
\subsection{Restriction and the ind-coherent quotient}
Throughout the paper $k$ is a field of characteristic zero and $Y$ a nonempty projective $k$-scheme. We write $\A=\Perf(Y)$ and let $\B$ be a small idempotent-complete pretriangulated dg (or stable enhanced) category with an enhanced fully faithful $k$-linear functor $i:\A\to\B$. Unless otherwise specified $\B$ is proper: its morphism complexes have finite-dimensional total cohomology. Smoothness means that the diagonal is a perfect bimodule. All functors and comparisons are $k$-linear and enhanced, and the underlying triangulated category is used when discussing roofs or t-structures. We may work with $k$-linear stable categories, enriched over complexes of $k$-vector spaces, or their dg models. For a smooth proper enhanced category, the $n$-Calabi--Yau hypothesis means that its Serre functor is equivalent to the shift $[n]$ in the enhanced sense; in particular the associated Serre duality is natural on mapping complexes. Throughout, eventual vanishing in a range of cohomological degrees means that a single weight threshold works for every degree in that range. The convention for shifts is $H^q(M[1])=H^{q+1}(M)$. We write $\langle P\rangle_N$ for the closure of $P$ under finite sums, shifts, summands and at most $N-1$ successive extension steps; $\operatorname{Rdim}$ denotes the Rouquier dimension \cite{Rouquier}, so generation in $N$ steps gives dimension at most $N-1$. A split-generator generates under finite sums, shifts, cones and summands.
For $K\in\B$ the right $\A$-module
\[
 E\longmapsto \RHom_{\B}(iE,K)
\]
is pseudo-perfect by properness. The identification of pseudo-perfect modules on the perfect category of a proper scheme with bounded coherent complexes (see \cite[Theorem A.1]{BVdB}, \cite{BNP,KL}, and \cite[Proposition 6.1(i)]{KS}) gives an exact enhanced functor
\begin{equation}\label{eq:p}
 p:\B\longrightarrow\Db(Y),\qquad pi(E)\simeq E,
 \qquad \RHom_{\B}(iE,K)\simeq\RHom_Y(E,pK).
\end{equation}

The right orthogonal to $i\Perf(Y)$ is precisely $\ker p$, by the detection of bounded coherent objects by perfect complexes. For now assume smoothness as well. The diagonal gives a split-generator and a finite generation bound for $\B$. We distinguish the following two extensions of the restriction functor.

The ind-extension of $i$ is fully faithful and has a continuous right adjoint $p_{\rm qc}:\ind(\B)\to\Dqc(Y)=\ind(\Perf(Y))$, given by module restriction. This is a localization with kernel $\mathcal N_{\rm qc}$; it agrees with $p$ on compact objects followed by the inclusion into $\Dqc(Y)$. In contrast, write
\[
 \mathcal U=\ind(\B),\qquad \mathcal V=\operatorname{IndCoh}(Y)=\ind(\Db(Y)),
 \qquad F=\ind(p):\mathcal U\longrightarrow\mathcal V.
\]
Here and below we use the stable enhanced ind-completions. Denote the canonical continuous functor to ordinary quasi-coherent complexes by
\[
 \Psi_Y:\mathcal V\longrightarrow\Dqc(Y).
\]
The standard t-structure on $\mathcal V$ extends the one on $\Db(Y)$ and is compatible with filtered colimits. By the bounded-below comparison theorem for ind-coherent sheaves \cite[Proposition 1.2.4]{Gaitsgory}, for every integer $a$ the functor $\Psi_Y$ is an equivalence on the subcategories in cohomological degrees $\geq a$. In particular, $\Psi_Y$ is conservative on bounded-below objects, although it need not be conservative on $\mathcal V$. We use $\operatorname{Loc}$ for the localizing subcategory generated by the indicated objects, allowing arbitrary coproducts.

\begin{lemma}[A uniform lower bound from the smooth diagonal]\label{lem:uniformlower}
Assume that $\B$ is smooth and proper, choose a split-generator $G$, and put $P=pG$. There is an integer $b$, independent of $N\in\mathcal U$, such that
\[
 \RHom_{\mathcal U}(G,N)\in D^{\geq a}(k)
 \quad\Longrightarrow\quad F(N)\in\mathcal V^{\geq a+b}.
\]
No t-structure on $\B$ or $\mathcal U$ is required.
\end{lemma}
\begin{proof}
Use Morita theory to identify $\mathcal U$ with the category of right dg modules over $A=\RHom_{\B}(G,G)$, and $G$ with $A$. The complex underlying the module for $N$ is $\RHom(G,N)$. Smoothness means that the diagonal $A$, as an $A$-$A$-bimodule, belongs to the thick closure of the free bimodule $A\otimes_k A$ (left action on the first factor, right action on the second). Fix a finite construction of this diagonal from that bimodule by finite sums, shifts, cones and retracts. The exact functor $N\otimes_A^{\mathbf L}(-)$ from bimodules to right modules carries this construction to one of $N\simeq N\otimes_A^{\mathbf L} A$ from $N\otimes_k A$, since $k$ is a field. The $k$-linear continuous functor $F$ sends the latter to $N\otimes_k P$, with $N$ regarded here just as a complex of vector spaces. If $P\in\mathcal V^{\geq l}$ and $N\in D^{\geq a}(k)$, this tensor product belongs to $\mathcal V^{\geq a+l}$: split the vector-space complex as a sum of shifted cohomology spaces and use closure of the bounded-below subcategories under coproducts. The fixed finite construction, including its shifts and cones, decreases the lower bound by at most a fixed integer. This yields the claimed $b$.
\end{proof}

\begin{theorem}[Automatic ind-coherent localization]\label{thm:autoind}
Let $Y$ and $i:\Perf(Y)\hookrightarrow\B$ satisfy the hypotheses of \eqref{eq:p}. Assume $\B$ smooth and proper. Then the right adjoint $J$ of $F=\ind(p)$ is fully faithful and continuous. Consequently there is an equivalence of presentable stable categories
\begin{equation}\label{eq:autoind}
 \mathcal U/\ker F\ \simeq\ \operatorname{IndCoh}(Y).
\end{equation}
Equivalently, $p$ is a homological epimorphism in the dg Morita sense. This does not assume a geometric realization of $\B$, a compatible heart, crepancy, or smoothness of $Y$.
\end{theorem}
\begin{proof}
The functor $F$ is continuous and takes compact objects to compact objects, since $p$ takes values in $\Db(Y)$. Its right adjoint $J$ exists and preserves coproducts: this follows by testing the coproduct comparison against the compact generators of $\mathcal U$ and using compactness of their images. Exactness then gives continuity of $J$.

For $E\in\Perf(Y)$ and any $N\in\mathcal U$, the restriction identity extends to
\begin{equation}\label{eq:extendedadj}
 \RHom_{\mathcal V}(E,FN)\simeq \RHom_{\mathcal U}(iE,N).
\end{equation}
The map from right to left is induced by $F$ and the natural identification $Fi(E)\simeq E$. On compact objects it is the restriction adjunction \eqref{eq:p}, including its unit. Both mapping-complex functors commute with filtered colimits of $N$, so this particular map is an equivalence on all of $\mathcal U$. Also, for every $V\in\mathcal V$,
\begin{equation}\label{eq:perfecttest}
 \RHom_{\mathcal V}(E,V)\simeq\RHom_{\Dqc(Y)}(E,\Psi_Y V).
\end{equation}
Both sides commute with filtered colimits of coherent compact objects in $\mathcal V$, since $E$ is compact in both relevant categories, and agree on $\Db(Y)$.

Let $M\in\mathcal V^{\geq a}$ and let $P=pG\in\mathcal V^{\leq u}$. Adjunction gives
\[
 \RHom_{\mathcal U}(G,JM)\simeq\RHom_{\mathcal V}(P,M)\in D^{\geq a-u}(k),
\]
by t-structure orthogonality. Lemma~\ref{lem:uniformlower} implies that $FJM$ is bounded below. Consider the counit $\epsilon_M:FJM\to M$. For every $E\in\Perf(Y)$, the map induced by $\epsilon_M$ on $\RHom_{\mathcal V}(E,-)$ is an isomorphism: by \eqref{eq:extendedadj} and adjunction it is the identification
\[
 \RHom_{\mathcal U}(iE,JM)\simeq\RHom_{\mathcal V}(FiE,M)
 \simeq\RHom_{\mathcal V}(E,M).
\]
These identifications use $FiE=E$ and the counit is the stated map by naturality of adjunction. By \eqref{eq:perfecttest} and compact generation of $\Dqc(Y)$ by $\Perf(Y)$, $\Psi_Y(\epsilon_M)$ is an isomorphism. Both $FJM$ and $M$ are bounded below, so bounded-below conservativity of $\Psi_Y$ makes $\epsilon_M$ itself an isomorphism.

In particular the counit is an isomorphism on all bounded coherent objects. Both $FJ$ and $1_{\mathcal V}$ preserve all small colimits. The full subcategory on which the counit is an equivalence is therefore stable and closed under colimits; it contains all the compact objects $\Db(Y)$, which generate $\mathcal V$ under colimits. Hence the counit is an isomorphism everywhere. This proves full faithfulness of $J$ and \eqref{eq:autoind}.
\end{proof}

\begin{corollary}[Retract density and generation bound]\label{cor:retractdensity}
Under Theorem~\ref{thm:autoind}, every $M\in\Db(Y)$ is a direct summand of $pK$ for some $K\in\B$. In particular, if $G$ strongly generates $\B$ in $N$ steps, then
\[
 \Db(Y)=\langle pG\rangle_N,
 \qquad \operatorname{Rdim}\Db(Y)\leq\operatorname{Rdim}\B.
\]
The same conclusion holds for any split-generator $G$ with its actual generation time.
\end{corollary}
\begin{proof}
Write $JM=\operatorname*{colim}_j K_j$ as a filtered colimit of compact objects of $\mathcal U$. By the counit and continuity, $M\simeq FJM=\operatorname*{colim}_j pK_j$. Since $M$ is compact in $\mathcal V$, its identity factors through one $pK_j$, giving a retract. The generation statement follows by applying the exact functor $p$ to the finite constructions of $K_j$ and taking a retract. Minimize the generation time over strong generators to obtain the Rouquier-dimension inequality. Smoothness and properness of $\B$ ensure existence of a strong generator via its diagonal.
\end{proof}

Retract density is not essential surjectivity of the original functor, nor does it assert fullness of the functor on its small image.

\begin{corollary}[The derived orbit-resolution algebra identity]\label{cor:dgidentity}
Set $A=\RHom_{\B}(G,G)$ and $C=\RHom_Y(P,P)$, with $P=pG$ and the morphism $A\to C$ induced by $p$ in compatible dg models. Then
\begin{equation}\label{eq:dgidentity}
 C\otimes_A^{\mathbf L} C\xrightarrow{\ \mathrm{mult}\ }C
\end{equation}
is a quasi-isomorphism of $C$-bimodules. In particular, restriction of scalars $D(C)\to D(A)$ is fully faithful. For an intrinsic mirror satisfying the full embedding, smoothness and properness assumptions, this is an automatic identity, independent of the actual Floer deformation coefficients.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:retractdensity} gives a split-generator $P$ for $\Db(Y)$. Under the resulting Morita equivalences $F$ is extension of scalars and $J$ is restriction of scalars. The counit on the free $C$-module is exactly multiplication in \eqref{eq:dgidentity}. Its being an equivalence in the derived category of right modules implies the stated bimodule quasi-isomorphism, since quasi-isomorphisms of dg bimodules are detected on underlying complexes.
\end{proof}

\subsection{Exactly what remains at the bounded level}
Let $\mathcal N_{\rm coh}=\ker F$. The compact intersection $\mathcal N_{\rm coh}\cap\B$ is $\ker p$. Define the unit-defect object
\[
 D_G=\operatorname{fib}(G\longrightarrow JFG)\in\mathcal U.
\]
\begin{theorem}[A single-object reduction of the compact-kernel question]\label{thm:compactreduction}
Under Theorem~\ref{thm:autoind},
\[
 \mathcal N_{\rm coh}=\operatorname{Loc}(D_G).
\]
The following conditions are equivalent:
\begin{enumerate}
\item $D_G\in\operatorname{Loc}(\ker p)$;
\item $\mathcal N_{\rm coh}=\operatorname{Loc}(\ker p)$;
\item the induced functor $(\B/\ker p)^\natural\to\Db(Y)$ is an equivalence, where $\natural$ denotes idempotent completion.
\end{enumerate}
Moreover the functor $\B/\ker p\to\Db(Y)$ is an equivalence without idempotent completion if and only if these equivalent conditions hold and the induced homomorphism $K_0(\B)\to G_0(Y)=K_0(\Db(Y))$ is surjective.

In the dg algebra model of Corollary~\ref{cor:dgidentity}, $D_G$ is the fiber of $A\to C$ considered as a morphism of right $A$-modules. Thus the remaining issue is whether this specific dg module is generated under coproducts and cones by the perfect $A$-modules annihilated by $-\otimes_A^{\mathbf L}C$.
\end{theorem}
\begin{proof}
The functor $\Gamma=\operatorname{fib}(1_{\mathcal U}\to JF)$ is exact and continuous, since $J$ and $F$ are so. By the counit identity its image is in $\mathcal N_{\rm coh}$, and $\Gamma$ is the identity on $\mathcal N_{\rm coh}$. Applying $\Gamma$ to the localizing generation of $\mathcal U$ by $G$ gives $\mathcal N_{\rm coh}=\operatorname{Loc}(\Gamma G)$. This proves the first equivalence. The second is precisely the compact localization theorem of Neeman \cite{Neeman} (see also \cite[Theorem 3.1 and Corollary 3.7]{Efimov} and \cite[Proposition 5.4(ii)]{KS}), applied to the compact-preserving localization $F$ of Theorem~\ref{thm:autoind}. The module description is the usual unit of extension and restriction of scalars.

Under condition (3), the functor from the uncompleted quotient is fully faithful with dense triangulated image in $\Db(Y)$ (every object of the latter is a retract of an object in the image). By Thomason's classification of dense triangulated subcategories \cite[Theorem 2.1]{Thomason}, this image is all of $\Db(Y)$ exactly when its classes generate $G_0(Y)$. The quotient functor $\B\to\B/\ker p$ is surjective on objects, so these classes generate precisely the image of $K_0(\B)\to G_0(Y)$. Conversely an equivalence without completion implies condition (3) and surjectivity of this homomorphism.
\end{proof}

\begin{remark}[The nontrivial extra hypothesis]
A homological epimorphism alone is not a localization of compact objects: the compact-generation condition in Theorem~\ref{thm:compactreduction} is essential to the compact localization theorem. The bounded-heart criterion of Theorem~\ref{thm:localization} still supplies full localization, without idempotent completion, when its hypotheses hold. Theorem~\ref{thm:autoind} proves the homological epimorphism assertion in this setting, but does not decide the compact-kernel question.
\end{remark}

\begin{proposition}[Two kernels and the ind-coherent defect]\label{prop:twokernels}
Let $\mathcal N_{\rm qc}$ be the quasi-coherent kernel defined above, and set $\mathcal S_Y=\ker\Psi_Y$. Then $p_{\rm qc}=\Psi_Y F$, and there is an induced equivalence
\[
 \mathcal N_{\rm qc}/\mathcal N_{\rm coh}\simeq\mathcal S_Y.
\]
The compact intersections of the two kernels inside $\mathcal U$ are identical, both equal to $\ker p$. If $Y$ is singular, then $\mathcal S_Y\ne0$ and $\mathcal S_Y\cap\mathcal V^c=0$; also $\mathcal N_{\rm coh}\ne0$. In particular, for singular $Y$ the strict inclusion $\mathcal N_{\rm coh}\subsetneq\mathcal N_{\rm qc}$ is invisible on compact source objects, whether or not the coherent kernel is compactly generated.
\end{proposition}
\begin{proof}
The identity of functors holds on compact source objects by construction and hence everywhere by continuity. Thus $F$ takes $\mathcal N_{\rm qc}$ to $\mathcal S_Y$, and $J$ takes $\mathcal S_Y$ to $\mathcal N_{\rm qc}$, with counit an equivalence. This restricted localization has kernel $\mathcal N_{\rm coh}$. On compact objects the comparison $\Psi_Y$ is the ordinary fully faithful inclusion of bounded coherent complexes; the compact-intersection assertions follow. If $\mathcal S_Y=0$, then $\Psi_Y$ would be an equivalence, since the ind-extension of $\Perf(Y)\hookrightarrow\Db(Y)$ is a fully faithful left adjoint to $\Psi_Y$ with composite the identity (by \eqref{eq:perfecttest} and continuity). An equivalence would identify the compact objects and force $\Db(Y)=\Perf(Y)$, which is false for singular $Y$. If $\mathcal N_{\rm coh}=0$, then $F$ would be an equivalence and $\Db(Y)$ would be proper as $\B$ is proper. At a singular closed point the skyscraper sheaf has nonzero self-Ext in arbitrarily high degrees, contradicting properness.
\end{proof}

\subsection{The compactness defect of the fully faithful right adjoint}
\begin{theorem}[Compact lifting and dualizing-perfect objects]\label{thm:compactlift}
Let $\omega_Y^\bullet$ be the dualizing complex of the projective scheme $Y$, and write $\mathbb D_Y(-)=R\mathcal Hom_Y(-,\omega_Y^\bullet)$. Under Theorem~\ref{thm:autoind}, for $M\in\Db(Y)$,
\begin{equation}\label{eq:compactlift}
 JM\in\B\quad\Longleftrightarrow\quad \mathbb D_Y(M)\in\Perf(Y).
\end{equation}
In particular, if $Y$ is Gorenstein of pure dimension, $JM$ is compact exactly when $M$ is perfect. If additionally $Y$ has trivial canonical bundle and $\B$ is Calabi--Yau of the same dimension, then $J(E)\simeq i(E)$ for every $E\in\Perf(Y)$.
\end{theorem}
\begin{proof}
The characterization of right homologically finite objects of $\Db(Y)$ is established in \cite[Proposition 6.1(ii)]{KS}, using Orlov's perfectness criterion \cite[Proposition 1.11]{Orlov} and Grothendieck duality. We explain its application to $J$. For a smooth proper dg algebra $A$, a right dg module is compact if and only if its underlying vector-space complex has finite-dimensional total cohomology. The forward direction uses properness; for the converse, tensor the finite construction of the diagonal by the module, as in Lemma~\ref{lem:uniformlower}. Thus $JM$ is compact exactly when $\RHom_Y(P,M)$ is perfect over $k$. By Corollary~\ref{cor:retractdensity}, this is equivalent to $\RHom_Y(N,M)$ being perfect over $k$ for every $N\in\Db(Y)$. Dualizing-complex biduality identifies the latter with the condition that $\RHom_Y(\mathbb D_Y M,N')$ is perfect over $k$ for every $N'\in\Db(Y)$. If $\mathbb D_Y M$ is perfect, this holds by projectivity and bounded coherence. Conversely, take $N'$ to be the skyscraper residue field at each closed point $y$. The global Ext groups in this test are the local Ext groups at $y$. Eventual vanishing is equivalent, by minimal free resolutions over the local ring, to finite projective dimension of $(\mathbb D_Y M)_y$. The perfect locus of a bounded coherent complex is open, and a nonempty closed complement would contain a closed point. Thus $\mathbb D_Y M$ is perfect. In the Gorenstein pure-dimensional case the dualizing complex is an invertible sheaf shifted by the dimension, so duality preserves and reflects perfectness. Finally weak crepancy (Proposition~\ref{prop:crepant}) represents $\RHom_Y(p(-),E)$ by $iE$, proving $JE\simeq iE$.
\end{proof}

Consequently, for a singular Gorenstein Calabi--Yau scheme, the fully faithful embedding $J$ of ind-coherent sheaves is genuinely a large-category construction: nonperfect coherent objects have no compact canonical right-adjoint lift. This is compatible with the retract lifts in Corollary~\ref{cor:retractdensity}, which need not be adjoint lifts.

\subsection{The quasi-coherent compact-kernel obstruction}
\begin{proposition}[Compact-kernel obstruction]\label{prop:kernel}
If $\B$ is homologically smooth and proper, and $Y$ is singular, then $\mathcal N_{\rm qc}$ cannot be generated as a localizing subcategory by objects compact in $\ind(\B)$. In particular, applying a compactly generated kernel localization theorem to this ordinary quasi-coherent restriction cannot prove a bounded coherent localization for singular $Y$.
\end{proposition}
\begin{proof}
If the kernel were generated by compact objects of the ambient category, compact localization would imply that $p_{\rm qc}$ takes compact objects to compact objects. Therefore $p(\B)\subset\Perf(Y)$. Corollary~\ref{cor:retractdensity} then implies $\Db(Y)=\Perf(Y)$, contrary to singularity. Alternatively, the right adjoint to $i$ would restrict to perfect complexes, making $\Perf(Y)$ an admissible subcategory of a smooth proper category; it would be smooth.
\end{proof}

\section{Bounded localization via t-structures}\label{sec:loc}
The preceding localization on ind-completions does not by itself prove that the small Verdier quotient is the bounded coherent derived category. In this section only the restriction identities \eqref{eq:p} are used; smoothness and even properness may be dropped if those identities are assumed. A compatible bounded heart yields a quotient without passing to the idempotent completion.
\begin{lemma}[Finite perfect approximation]\label{lem:approx}
For each $M\in\Db(Y)$ and integer $a$ there is a perfect complex $E$ and a map $E\to M$ with cone in $D^{\leq a-2}(Y)$. If $M\in D^{\geq a}(Y)$, the induced map $\tau^{\geq a}E\to M$ is an isomorphism.
\end{lemma}
\begin{proof}
A projective scheme has an ample line bundle and the resolution property. A bounded-above coherent complex admits a bounded-above locally free resolution with finite-rank terms (equivalently one may successively approximate by finite sums of negative ample powers). Take a sufficiently long finite brutal truncation with lowest retained degree at most $a-1$. The map to $M$ then has cone in $D^{\leq a-2}(Y)$. The long exact cohomology sequence gives isomorphisms in all degrees at least $a$; when $M\in D^{\geq a}(Y)$ the map factors uniquely in the homotopy category through $\tau^{\geq a}E$, giving the claimed isomorphism. No finite projective dimension of $M$ is required.
\end{proof}

\begin{theorem}[Abstract Verdier localization]\label{thm:localization}
Assume \eqref{eq:p}. Suppose $\B$ admits a bounded t-structure $\mathfrak t$ for which $p$ is t-exact with respect to the standard t-structure on $\Db(Y)$. Then $p$ induces an equivalence
\begin{equation}\label{eq:loc}
 \B/\ker(p)\ \xrightarrow{\ \sim\ }\ \Db(Y).
\end{equation}
In particular, no geometric realization of $\B$, no categorical smoothness assumption, and no prior identification of monodromy with tensoring by a line bundle are needed for this assertion.
\end{theorem}
\begin{proof}
The quotient functor is defined since $p$ kills its kernel. For essential surjectivity take $M\in\Db(Y)$ and choose $a$ with $M\in D^{\geq a}(Y)$. Choose $E\to M$ by Lemma~\ref{lem:approx}. Set $Q=\tau_{\mathfrak t}^{\geq a}i(E)\in\B$. By t-exactness and $pi(E)\simeq E$, we get $pQ\simeq\tau^{\geq a}E\simeq M$.

For fullness, take $K_1,K_2\in\B$ and a morphism $u:pK_1\to pK_2$. Choose $a$ with $K_1,K_2\in\B^{\geq a}_{\mathfrak t}$; hence $pK_1\in D^{\geq a}(Y)$. Choose $b:E\to pK_1$ with cone in $D^{\leq a-2}$. Adjunction \eqref{eq:p} lifts $b$ and $ub$ to maps $i(E)\to K_1$ and $i(E)\to K_2$. The truncation triangle
\[
 U\longrightarrow i(E)\longrightarrow Q\longrightarrow U[1],
 \qquad U\in\B^{\leq a-1},\quad Q=\tau^{\geq a}_{\mathfrak t}i(E)
\]
gives an isomorphism
\[\Hom_{\B}(Q,K_j)\xrightarrow{\sim}\Hom_{\B}(i(E),K_j),\]
since both $\Hom(U,K_j)$ and $\Hom(U[1],K_j)$ vanish. Thus the two lifts uniquely factor as $s:Q\to K_1$ and $v:Q\to K_2$. Applying $p$ shows that $ps$ is invertible and $pv=u\,ps$. The roof $K_1\xleftarrow{s}Q\xrightarrow{v}K_2$ represents a preimage of $u$.

For faithfulness, first take $w:K_1\to K_2$ with $pw=0$. Use the same $a,E,b,Q,s$. The composite $i(E)\to K_1\xrightarrow{w}K_2$ vanishes by \eqref{eq:p}. The injectivity just proved gives $ws=0$. As $ps$ is an isomorphism, $s$ is inverted in the quotient and $w$ vanishes there. Every morphism in the Verdier quotient is represented by a roof; if its image is zero, its numerator has zero image, so the preceding argument applies. This proves faithfulness.
\end{proof}

\begin{remark}
The argument uses only bounded truncations of finite perfect approximations, not a pullback functor defined on all bounded coherent complexes. This is useful for an intrinsic mirror, where only the functor on perfect objects is initially available. It is related in spirit to the truncation argument in the geometric localization theorem of Shen--Sun \cite{SS}, but its hypothesis and its proof are formulated for an abstract enhanced category.
\end{remark}

\subsection{A one-tilt construction of the required t-structure}
Fix an ample line bundle $H$ on $Y$. We now give a criterion for the hypothesis of Theorem~\ref{thm:localization} in terms of a preexisting heart and negative orbit objects. A heart is Noetherian if every object satisfies the ascending chain condition on subobjects.

\begin{theorem}[One-tilt criterion]\label{thm:tilt}
Suppose \eqref{eq:p} and suppose $\B$ has a bounded t-structure with Noetherian heart $\mathcal H$. Assume that
\begin{enumerate}
\item $p(\mathcal H)\subset D^{[0,1]}(Y)$;
\item $i(H^{-m})\in\mathcal H$ for all sufficiently large $m$.
\end{enumerate}
Then there is a bounded t-structure on $\B$, obtained by one Happel--Reiten--Smal\o\ tilt of $\mathcal H$, for which $p$ is t-exact. Consequently \eqref{eq:loc} holds.
\end{theorem}
\begin{proof}
Define
\[
 \mathcal T=\{T\in\mathcal H:H^1(pT)=0\},\qquad
 \mathcal F=\{F\in\mathcal H:\Hom_{\mathcal H}(\mathcal T,F)=0\}.
\]
The long cohomology exact sequence and the amplitude hypothesis imply that $\mathcal T$ is closed under extensions and quotients in $\mathcal H$. Noetherianity gives a maximal $\mathcal T$-subobject of every object: the sum of two such subobjects is in $\mathcal T$, and the quotient by a maximal one has no nonzero $\mathcal T$-subobject, hence receives no nonzero maps from $\mathcal T$. Thus $(\mathcal T,\mathcal F)$ is a torsion pair.

Every sufficiently negative ample power $i(H^{-m})$ is in $\mathcal T$ by $pi(H^{-m})=H^{-m}$. If $F\in\mathcal F$, adjunction gives
\[
 0=\Hom_{\B}(i(H^{-m}),F)=\mathbb H^0(Y,pF\otimes H^m).
\]
For large $m$ this equals $H^0(Y,H^0(pF)\otimes H^m)$ by Serre vanishing. Global generation for large $m$ implies $H^0(pF)=0$. Thus $pT$ is a sheaf and $pF[1]$ is a sheaf, both in degree zero. The HRS tilt \cite{HRS} has heart
\[
 \mathcal H^\sharp=\la\mathcal F[1],\mathcal T\ra_{\mathrm{ext}}.
\]
It is bounded, and $p(\mathcal H^\sharp)\subset\Coh(Y)$. An exact functor between bounded t-categories carrying the heart into the heart is t-exact, by finite Postnikov filtrations. Apply Theorem~\ref{thm:localization}.
\end{proof}

\begin{proposition}[Iterated amplitude reduction]\label{prop:iterated}
Replace the first condition in Theorem~\ref{thm:tilt} by $p(\mathcal H)\subset D^{[0,d]}(Y)$, $d\geq1$. At each step with current amplitude $[0,e]$, set
\[
 \mathcal T_e=\{T:H^e(pT)=0\},\qquad \mathcal F_e=\mathcal T_e^\perp\cap\mathcal H_e.
\]
If these pairs are torsion pairs in their current hearts (in particular, this holds if each current heart is Noetherian), then at most $d$ successive HRS tilts make $p$ t-exact. The localization \eqref{eq:loc} follows.
\end{proposition}
\begin{proof}
For $e\geq1$, $\mathcal T_e$ contains all sufficiently negative orbit objects and is closed under extensions and quotients. The same Serre argument shows $H^0(pF)=0$ for $F\in\mathcal F_e$. Consequently $pT$ and $pF[1]$ have amplitude $[0,e-1]$. The negative orbit objects remain in the tilted heart because they belong to $\mathcal T_e$. Induction gives the assertion. Noetherianity of the initial heart alone does not assert Noetherianity of all the tilted hearts.
\end{proof}

\section{Restriction of the diagonal and reconstruction of singularities}\label{sec:gen}
Resume the smooth proper hypotheses of Section~\ref{sec:indcoh}, and put $P=pG$ for a split-generator $G$. In addition to the Rouquier-dimension estimate, one obtains a restriction statement for the geometric diagonal with the same finite generation bound.

\begin{theorem}[Restricted-diagonal generation]\label{thm:gen}
There is a finite $N$ such that
\[
 \Db(Y)=\la P\ra_N.
\]
More precisely, if the diagonal of $\B$ belongs to the $N$-step closure of $G^\vee\boxtimes G$, the same $N$ works, and for some $Q\in\Db(Y)$ one has
\begin{equation}\label{eq:diag}
 \OO_{\Delta_Y}\in\la Q\boxtimes P\ra_N\quad\text{in }\Db(Y\times Y).
\end{equation} If the diagonal is constructed in $N$ steps from a pair of possibly different generators, the bound holds for the image of the second one. In particular, $\operatorname{Rdim}\Db(Y)\leq\operatorname{Ddim}(\B)$, where the diagonal dimension is the least $N-1$ for which the diagonal belongs to the $N$-step closure of an external product of two objects (equivalently, one may enlarge both to split-generators).
\end{theorem}
\begin{proof}
Smoothness and split-generation imply that the diagonal $\Delta_{\B}$ is obtained in finitely many steps from $G^\vee\boxtimes G$; here the two factors denote representable left and right modules. Restrict both variables along $i$. Full faithfulness identifies the restricted diagonal with $\Delta_{\A}$. The external generator restricts to a product of pseudo-perfect modules. Under Morita duality $\A^{\mathrm{op}}\simeq\A$ via perfect-complex duality, and the product/kernel identification for perfect categories \cite{Toen,BNP}, we obtain some $Q\in\Db(Y)$ and
the inclusion \eqref{eq:diag}.
Properness ensures bounded coherence of the two factors; external products here are over the field. The diagonal module corresponds to the structure sheaf of the geometric diagonal because its evaluations on perfect external products give the defining perfect-category Hom complexes.

For the generation estimate, one can work entirely in the source category. In the dg module model, apply the diagonal bimodule construction to an arbitrary $K\in\B$ by tensoring over the source. The diagonal acts as the identity, and the external bimodule acts by $\RHom_{\B}(G,K)\otimes_k G$. Properness makes the vector-space complex perfect, so its tensor product with $G$ is a finite sum of shifts of $G$ up to equivalence. Thus $\B=\la G\ra_N$. More generally, for an external product from generators $G_1,G_2$, the same argument uses $\RHom_{\B}(G_1,K)\otimes_k G_2$ and gives $\B=\la G_2\ra_N$. Corollary~\ref{cor:retractdensity} now gives the corresponding $N$-step bound for $\Db(Y)$. Minimizing the diagonal generation time gives the stated dimension inequality. This argument does not require extracting finite constructions from an infinite-coproduct closure in $\Dqc(Y)$.
\end{proof}

\begin{theorem}[Detection of singularities and complete-intersection complexity]\label{thm:sing}
Under the assumptions of Theorem~\ref{thm:gen},
\begin{equation}\label{eq:sing}
 \Sing(Y)=\NP(P):=\{y:P_y\notin\Perf(\OO_{Y,y})\}.
\end{equation}
Let $R=\OO_{Y,y}$ and let $\beta_j^R(P_y)=\dim_{\kk(y)}H^{-j}(P_y\otimes_R^{\mathbf L}\kk(y))$. Then $R$ is a complete intersection if and only if these Betti numbers have polynomially bounded growth. In that case
\[
 \cx_R(P_y)=\operatorname{edim}(R)-\dim(R),
\]
where complexity is the least nonnegative growth exponent $c$ for the bound $O(j^{c-1})$, with complexity zero for eventual vanishing. Moreover the exponential curvature $\limsup_{j\to\infty}\sqrt[j]{\beta_j^R(P_y)}$ equals the curvature of the residue field.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:gen} to the coherent sheaf $\OO_{\overline{\{y\}}_{\mathrm{red}}}$ on $Y$. Localization at $y$ is exact and preserves retracts, so $\kk(y)\in\thick(P_y)$. If $P_y$ is perfect, the residue field has finite projective dimension. By the Auslander--Buchsbaum--Serre criterion, $R$ is regular. The converse follows from regularity. Since $k$ has characteristic zero, regularity and smoothness agree here.

The Tor long exact sequences show that polynomial complexity and exponential curvature cannot increase under passing to the thick closure of a fixed bounded complex; finite shifts do not affect growth rates. Thus $\cx_R(\kk(y))\leq\cx_R(P_y)$. The residue field has polynomially bounded Betti numbers precisely for a complete intersection, and its complexity is the embedding codimension $c$ in that case, by the classical formula $P_\kk(t)=(1+t)^e/(1-t^2)^c$ with $e=\operatorname{edim}R$. All finite modules have complexity at most $c$ over a complete intersection; bounded complexes inherit the bound by finite truncations. For curvature, the standard bound by residue-field curvature for all finite modules, and then for bounded complexes, together with the opposite inequality from thick generation, gives equality (see \cite{Avramov}).
\end{proof}

\begin{proposition}[Weak crepancy]\label{prop:crepant}
Assume in addition that $Y$ is a projective Gorenstein scheme of pure dimension $n$ with $\omega_Y\simeq\OO_Y$, and that $\B$ is $n$-Calabi--Yau (its Serre functor is $[n]$). Then for $E\in\Perf(Y)$ and $K\in\B$ one has
\[
 \RHom_{\B}(iE,K)\simeq\RHom_Y(E,pK),\qquad
 \RHom_{\B}(K,iE)\simeq\RHom_Y(pK,E).
\]
Together with $pi=1$, these are the standard weak crepant categorical resolution identities \cite{Kuznetsov,KL,KS}. Smoothness of $\B$ gives a smooth categorical resolution in this sense; no Verdier localization is asserted by this proposition alone.
\end{proposition}
\begin{proof}
The first identity is \eqref{eq:p}. The second follows by $n$-Calabi--Yau duality in $\B$ and proper Gorenstein duality on $Y$: for perfect $E$ and bounded coherent $M$, $\RHom_Y(M,E)\simeq\RHom_Y(E,M[n])^\vee$. Apply this to $M=pK$.
\end{proof}

\begin{theorem}[A single-generator equivalence criterion]\label{thm:equiv}
Suppose $\B$ is smooth, proper, nonzero and $n$-Calabi--Yau, with $\HH^0(\B)=k$. Under \eqref{eq:p} the following are equivalent:
\begin{enumerate}
\item $Y$ is smooth;
\item $pG$ is perfect;
\item every $pK$ is perfect, $K\in\B$;
\item $i:\Perf(Y)\to\B$ is an equivalence.
\end{enumerate}
\end{theorem}
\begin{proof}
Theorem~\ref{thm:sing} gives (1) if and only if (2). Split-generation gives (2) if and only if (3). Under (3), $i$ admits a right adjoint with values in $\Perf(Y)$, so its image has a semiorthogonal complement. The Serre functor $[n]$ makes this an orthogonal decomposition. A nontrivial orthogonal decomposition gives a nontrivial idempotent in $\HH^0(\B)$, excluded by the hypothesis. The image is nonzero, so the complement vanishes. Conversely (4) implies smoothness of $\Perf(Y)$ and hence of $Y$.
\end{proof}

\begin{remark}[Singularity category and module growth]
The idempotent completion of the quotient $D_{\rm sg}(Y)=\Db(Y)/\Perf(Y)$ is generated in at most $N$ steps by the image of $P$. For an ample polarization $H$ and $M_K^q=\bigoplus_{m\geq0}\Hom^q_{\B}(i(H^{-m}),K)$, Serre vanishing and the section module construction give a finitely generated module over the section ring $\bigoplus_{m\geq0}H^0(Y,H^m)$. In high degrees its Hilbert function is that of $H^q(pK)$, and its polynomial degree is the dimension of the support of that sheaf when nonzero. In a Floer application this is a statement about the negative orbit. It assumes the ring action is the compatible Yoneda action. A graded ring whose Proj is $Y$ can be used instead if it agrees with the section ring in sufficiently large degrees, or via a suitable Veronese.
\end{remark}

\paragraph{A caution on perfectness.} The restriction functor does not generally take values in $\Perf(Y)$. For instance, if $f:Z\to Y$ is a projective resolution with $Rf_*\OO_Z=\OO_Y$, then $Lf^*:\Perf(Y)\hookrightarrow\Perf(Z)$ is fully faithful and $p=Rf_*$. Over an algebraically closed field, a closed point $z$ over a singular closed point $y$ has $Rf_*k(z)=k(y)$, which is not perfect. This issue persists for crepant resolutions.

\section{Relative tilting and reconstruction of an NCCR}\label{sec:nccr}
Kuznetsov \cite[Theorem 5.2]{Kuznetsov} obtains a sheaf of algebras of finite homological dimension from a geometric resolution with a suitable tilting bundle. Here the input is a module category and an orbit vanishing condition. The point of Theorem~\ref{thm:nccr} is to identify the resulting algebra with the endomorphism sheaf of its distinguished column, including at singular points.

The compact-kernel question is a telescope question. We do not infer a compact-generation theorem from smoothness alone. Krause's characterization by ideals of morphisms on compact objects \cite{Krause} explains this distinction. Instead of assuming the general telescope property, we now give a constructive, polarized sufficient condition for full bounded localization and for recognition of an actual noncommutative crepant resolution (NCCR). The two reconstruction routes below impose additional structure on the given category and embedding.

\subsection{A compatible action of the perfect category}
In the setup of \eqref{eq:p}, assume $\B$ is smooth and proper. In addition suppose that $\B$ is a module category over the symmetric monoidal category $\Perf(Y)$: there is a coherent enhanced, exact, unital action
\[
 (E,K)\longmapsto E\cdot K,\qquad E\in\Perf(Y),\ K\in\B,
\]
with the usual coherent associativity and unit equivalences. Assume that for $L=i(\OO_Y)$ the identification $i(E)\simeq E\cdot L$ is natural in $E$. For a prescribed pair $(H,T)$ we further require an enhanced equivalence $H\cdot(-)\simeq T$ whose iterates, on $L$, realize the prescribed orbit comparison and its section maps. In an intrinsic mirror application $T$ is the monodromy (or the appropriate power after regrading). This is a genuine extension of the polarized action from the image of $i$ to all objects; it is not implied by its effect on the orbit of $L$.

Let $G$ be a split-generator of $\B$ containing $L$ as a direct summand; one can always adjoin $L$ to a split-generator, but the vanishing conditions below must be checked for that chosen sum. The action extends by ind-completion to an action of $\Dqc(Y)=\ind(\Perf(Y))$ on $\mathcal U=\ind(\B)$. Define the internal Hom object by
\[
 \RHom_Y(E,\underline{\Hom}_Y(K,K'))\simeq
 \RHom_{\mathcal U}(E\cdot K,K')\quad(E\in\Dqc(Y)).
\]
It exists as the right adjoint, evaluated at $K'$, of $E\mapsto E\cdot K$. Put $\mathscr E=\underline{\Hom}_Y(G,G)$, with the algebra structure induced by composition. The right-module convention is that a map out of $G$ is acted on by precomposition. The inclusion and projection of $L$ give an idempotent $e\in\mathscr E$ in a compatible model (equivalently use the two-object summand decomposition of the enriched endomorphism algebra).

\begin{lemma}[Relative Morita model]\label{lem:relativeMorita}
With these assumptions, for compact $K,K'\in\B$ the internal Hom is bounded coherent as an $\OO_Y$-complex. There is a $\Dqc(Y)$-linear equivalence
\begin{equation}\label{eq:relativeMorita}
 \mathcal U\simeq \operatorname{Mod}_{\mathscr E}(\Dqc(Y)),\qquad
 K\longmapsto \underline{\Hom}_Y(G,K).
\end{equation}
It takes $G$ to the free right module $\mathscr E$. The corner $e\mathscr E e$ is equivalent to $\OO_Y$, and $p(K)$ corresponds to the underlying complex $\underline{\Hom}_Y(G,K)e$ for compact $K$.
\end{lemma}
\begin{proof}
For perfect $E$ and compact $K,K'$, $E\cdot K$ is compact, so $\RHom_{\mathcal U}(E\cdot K,K')$ has finite-dimensional total cohomology by properness. The pseudo-perfect representation on $\Perf(Y)$ used in \eqref{eq:p} shows that the internal Hom is bounded coherent: its restriction to perfect tests agrees with that of a bounded coherent complex, and these tests generate $\Dqc(Y)$.

For the adjunction $E\mapsto E\cdot G$ and $N\mapsto\underline{\Hom}_Y(G,N)$, the right adjoint is conservative because $G$ generates $\mathcal U$. It is continuous: testing the comparison for a coproduct by a perfect $E$ reduces to compactness of $E\cdot G$. Exactness then gives preservation of colimits. For a dualizable $E$ the projection formula follows from the action, adjunction and duality of $E$; continuity extends it to arbitrary $E$ in $\Dqc(Y)$. The induced monad on $\Dqc(Y)$ is consequently $E\mapsto E\otimes^{\mathbf L}\mathscr E$, with multiplication given by composition. Monadicity gives \eqref{eq:relativeMorita} (the inverse sends the free module to $G$). Finally, full faithfulness of $i$ identifies $\underline{\Hom}_Y(L,L)$ with $\OO_Y$ by testing against perfect $E$. The summand of maps from $L$ identifies $\underline{\Hom}_Y(G,K)e$ with $\underline{\Hom}_Y(L,K)$, which is $p(K)$ by \eqref{eq:p} and the compatibility of the action with $i$.
\end{proof}

\begin{theorem}[Relative tilting gives full bounded localization]\label{thm:relativeTilt}
Assume the compatible action above. Suppose for a chosen $G\supset L$ and all sufficiently large $m$,
\begin{equation}\label{eq:tiltvanish}
 \Hom_{\B}(G,H^m\cdot G[q])=0\quad(q\ne0).
\end{equation}
Then $\mathscr E$ is equivalent to an ordinary coherent sheaf of $\OO_Y$-algebras $\mathscr A=H^0(\mathscr E)$. There are enhanced equivalences
\begin{equation}\label{eq:tiltEquiv}
 \B\simeq D^b\Coh(Y,\mathscr A),\qquad e\mathscr A e=\OO_Y,
 \qquad p(N)=Ne.
\end{equation}
Here $D^b\Coh(Y,\mathscr A)$ is the bounded coherent derived category of right modules. Moreover, for every affine open $V\subseteq Y$, the ordinary algebra $\mathscr A(V)$ has finite left and right global dimension. In particular $p$ is t-exact in the displayed model, and
\begin{equation}\label{eq:tiltquotient}
 \B/\ker p\ \simeq\ \Db(Y)
\end{equation}
without idempotent completion. The compact-kernel condition of Theorem~\ref{thm:compactreduction} follows in this case.
\end{theorem}
\begin{proof}
By the projection formula,
\[
 \RHom_{\B}(G,H^m\cdot G)\simeq R\Gamma(Y,\mathscr E\otimes H^m).
\]
Since $\mathscr E$ is bounded coherent by Lemma~\ref{lem:relativeMorita}, Serre vanishing identifies the degree-$q$ cohomology of the right side for $m\gg0$ with $H^0(Y,H^q(\mathscr E)\otimes H^m)$. Global generation in high degree implies that \eqref{eq:tiltvanish} is equivalent to $H^q(\mathscr E)=0$ for $q\ne0$. An algebra object concentrated in degree zero is equivalent as an algebra to its ordinary degree-zero cohomology algebra. This can also be seen on affine charts by the nonpositive truncation and passage to degree zero; the construction is compatible with restriction. Thus \eqref{eq:relativeMorita} identifies $\mathcal U$ with the quasi-coherent derived category of $\mathscr A$-modules.

Its compact objects, generated thickly by the free sheaf module $\mathscr A$ (the image of the chosen global split-generator), are bounded coherent. Conversely, if $N$ is a bounded coherent module, $\RHom_{\mathcal U}(G,N)=R\Gamma(Y,N)$ has finite-dimensional total cohomology. Under the global dg Morita model $A_0=\RHom_{\B}(G,G)$, this is a pseudo-perfect $A_0$-module. The smooth diagonal of $A_0$ expresses any such module as a finite construction from $A_0$: tensor a finite bimodule construction of the diagonal with that module, whose underlying vector-space complex is perfect. Hence $N$ is compact. This proves the small equivalence of \eqref{eq:tiltEquiv}. The rightmost formula and corner identity follow from the lemma. The functor $N\mapsto Ne$ on modules is exact, since $e$ is an idempotent. It follows that the standard bounded module t-structure gives a compatible t-structure for $p$, and Theorem~\ref{thm:localization} proves \eqref{eq:tiltquotient}.

For an affine open $j:V\hookrightarrow Y$, restriction on the quasi-coherent $\mathscr A$-module categories is a continuous localization: the derived direct image along the quasi-compact open immersion is fully faithful (and the categories here are the quasi-coherent derived categories over a finite algebra on a noetherian separated scheme). Restriction carries $G$ to the free module $\mathscr A|_V$, a compact generator on the affine. Thus the dg Morita model of this localization is induced by $A_0\to A_V=\mathscr A(V)$, and its counit gives $A_V\otimes_{A_0}^{\mathbf L}A_V\simeq A_V$. Base change of the smooth $A_0$-diagonal along this map identifies the resulting bimodule with the $A_V$-diagonal. A finite construction from free $A_0$-bimodules becomes a finite construction from free $A_V$-bimodules. Hence the ordinary algebra $A_V$ is smooth over $k$. A finite projective bimodule resolution of an ordinary smooth algebra bounds both its left and right global dimensions: tensor the resolution with an arbitrary one-sided module and note that a free bimodule produces a free one-sided module over the field. This gives the last assertion.
\end{proof}

\subsection{Crepancy, a one-sided vanishing criterion, and the endomorphism ring}
For this subsection assume additionally that $Y$ is geometrically integral, normal and projective, Gorenstein of pure dimension $n$, with $\omega_Y\simeq\OO_Y$, and that $\B$ is $n$-Calabi--Yau with no nontrivial orthogonal direct-sum decomposition (for example $\HH^0(\B)=k$). The normal Gorenstein hypothesis is imposed on $Y$ itself. In applications to degenerations it cannot be replaced by a hypothesis on a special fiber.

\begin{theorem}[Polarized reconstruction of an NCCR]\label{thm:nccr}
Under these assumptions on the compatible action, it suffices to check the one-sided vanishing
\begin{equation}\label{eq:onesided}
 \Hom_{\B}(G,H^m\cdot G[q])=0\quad(q>0,\ m\gg0).
\end{equation}
Then all conclusions of Theorem~\ref{thm:relativeTilt} hold. In addition the coherent module $M=\mathscr A e$ is maximal Cohen--Macaulay and reflexive, contains $\OO_Y$ as a summand, and the action homomorphism is an isomorphism
\begin{equation}\label{eq:nccr}
 \boxed{\ \mathscr A\simeq\mathcal End_{\OO_Y}(M).\ }
\end{equation}
The algebra $\mathscr A$ is maximal Cohen--Macaulay over $Y$, has finite global dimension on affine opens, and is Morita equivalent to $\OO_Y$ over the regular locus. Thus on every affine open its algebra is an NCCR in the sense of Van den Bergh \cite{VdB}. The noncommutative model is recovered from the chosen generator and its relative Hom algebra, without a previously known smooth geometric mirror.
\end{theorem}
\begin{proof}
\emph{Relative duality and one-sided vanishing.} Let $\mathbb D_Y$ be duality with the dualizing complex $\OO_Y[n]$. For every perfect $E$, proper duality, the projection formula and the Serre functor of $\B$ give natural equivalences
\begin{align*}
 \RHom_Y(E,\mathbb D_Y\mathscr E)
 &\simeq R\Gamma(Y,E\otimes\mathscr E)^\vee\\
 &\simeq \RHom_{\B}(G,E\cdot G)^\vee\\
 &\simeq \RHom_{\B}(E\cdot G,G[n])\\
 &\simeq \RHom_Y(E,\mathscr E[n]).
\end{align*}
Here $(-)^\vee$ denotes vector-space duality. Perfect tests, naturally in $E$, identify $\mathbb D_Y\mathscr E\simeq\mathscr E[n]$. In particular,
\begin{equation}\label{eq:reldual}
 R\mathcal Hom_Y(\mathscr E,\OO_Y)\simeq\mathscr E.
\end{equation}
By the same Serre argument as above, \eqref{eq:onesided} implies $\mathscr E\in D^{\leq0}(Y)$. The derived dual of a bounded-above complex in degrees at most zero into the degree-zero sheaf $\OO_Y$ is in $D^{\geq0}(Y)$ (locally by truncations or the Ext spectral sequence). Equation \eqref{eq:reldual} therefore forces $\mathscr E$ to be concentrated in degree zero. Theorem~\ref{thm:relativeTilt} applies.

\emph{Cohen--Macaulayness.} Equation \eqref{eq:reldual} now gives $\mathcal Ext^q_Y(\mathscr A,\OO_Y)=0$ for $q>0$. At a Gorenstein local ring, local duality identifies this condition for a finite module with maximal Cohen--Macaulayness. Thus $\mathscr A$ is maximal Cohen--Macaulay and reflexive over the normal integral scheme $Y$. Both $M=\mathscr A e$ and $e\mathscr A$ are direct summands as $\OO_Y$-modules and are maximal Cohen--Macaulay and reflexive as well. The summand $e\mathscr A e$ of $M$ is $\OO_Y$.

\emph{Nondegeneracy of the corner multiplication.} We next prove that multiplication, followed by the identification $e\mathscr A e=\OO_Y$, gives an equivalence
\begin{equation}\label{eq:cornerdual}
 e\mathscr A\ \longrightarrow\ R\mathcal Hom_Y(\mathscr A e,\OO_Y).
\end{equation}
For clarity, one can check this without choosing a bimodule refinement of the duality \eqref{eq:reldual}. For $E=H^m$, the map induced on $\RHom_Y(E^{-1},-)$ by \eqref{eq:cornerdual} is the map
\[
 \RHom_{\B}(G,i(E))\longrightarrow\RHom_Y(pG,E)
\]
induced by $p$, using the action and relative Morita description. For any degree $q$, pair the source with $\Hom_{\B}(i(E),G[n-q])$ by the Calabi--Yau Serre trace. Pair the target with $\Hom_Y(E,pG[n-q])$ by Gorenstein duality (valid since $E$ is perfect). These second factors are identified by \eqref{eq:p}. The compositions agree under $p$ by functoriality and $pi=1$. More explicitly, for $a:G\to i(E)[q]$ and $b:i(E)\to G[n-q]$, the composition $a[n-q]\circ b$ maps under $p$ to $(pa)[n-q]\circ pb$. Both trace functionals on this common one-dimensional space $\Hom^n(i(E),i(E))\simeq\Hom^n(E,E)$ are nonzero: Serre duality pairs it perfectly with the identity, since $E$ is a line bundle and $H^0(Y,\OO_Y)=k$. Hence for some $\lambda_E\in k^\times$,
\[
 \operatorname{tr}_Y\bigl((pa)[n-q]\circ pb\bigr)
 =\lambda_E\operatorname{tr}_{\B}\bigl(a[n-q]\circ b\bigr).
\]
The map $b\mapsto pb$ is an isomorphism by \eqref{eq:p}, and both pairings are perfect. Thus the linear map $a\mapsto pa$ is an isomorphism for every $m,q$. This verifies the specific map induced by corner multiplication, not just an abstract self-duality of the two sheaves. Testing by all ample powers detects the cone, giving \eqref{eq:cornerdual}.

\emph{The matrix block on the regular locus.} On $Y_{\mathrm{reg}}$, all maximal Cohen--Macaulay sheaves above are locally free. Work over a sufficiently small affine neighborhood there and write $R$ for its ring and $D$ for the algebra of $\mathscr A$. By \eqref{eq:cornerdual}, $eD$ is the $R$-dual of the finite projective module $De$, via multiplication. The multiplication map
\[
 De\otimes_R eD\longrightarrow D
\]
is injective: its composite with the action on $De$ is the usual isomorphism to $\operatorname{End}_R(De)$. Its image is the ideal $DeD$. The preimage of the identity endomorphism of $De$ gives a unit $u$ of this matrix ideal. It is a central idempotent of $D$: for any $a\in D$, the elements $ua$ and $au$ in the ideal act in the same way on $De$, so are equal by injectivity. These idempotents glue uniquely to a central idempotent on the regular locus. Since $\mathscr A$ is reflexive and the complement of that locus has codimension at least two, the section extends uniquely to a global section $u$ of $\mathscr A$. Its identities $u^2=u$ and centrality hold everywhere by torsion-freeness. It is nonzero since $e\mathscr A e=\OO_Y$. If $1-u\ne0$, the decomposition of the algebra by these central idempotents splits the bounded coherent module category in \eqref{eq:tiltEquiv} into two nonzero orthogonal summands, contrary to the assumption on $\B$. Therefore $u=1$. On $Y_{\mathrm{reg}}$ the action $\mathscr A\to\mathcal End(M)$ is consequently an isomorphism and the corner is full there.

\emph{Extension and the NCCR property.} On a normal integral scheme, the endomorphism sheaf of a reflexive sheaf is reflexive, and maps between reflexive sheaves are determined by their restriction to the complement of a subset of codimension at least two. Thus the action extends the isomorphism on the regular locus to \eqref{eq:nccr} on all of $Y$. By Theorem~\ref{thm:relativeTilt}, the algebra of this endomorphism sheaf on any affine open has finite global dimension. Its maximal Cohen--Macaulay property and reflexivity of $M$ give an NCCR by the finite-global-dimension characterization over a normal Gorenstein ring \cite[Lemma 4.2]{VdB}. No existence assertion for an ordinary smooth scheme resolving $Y$ was needed.
\end{proof}

\begin{corollary}[The exceptional kernel is supported exactly on the singular locus]\label{cor:nccrkernel}
In Theorem~\ref{thm:nccr}, let $\mathscr Q=\mathscr A/\mathscr A e\mathscr A$. Then
\[
 \operatorname{Supp}(\mathscr Q)=\Sing(Y),\qquad
 \ker(p)=\{N\in D^b\Coh(Y,\mathscr A):H^q(N)e=0\ \forall q\}.
\]
The latter thick subcategory is generated by coherent $\mathscr Q$-modules, considered as $\mathscr A$-modules in degree zero. If $Y$ has only isolated singularities, it is the thick closure of the finite direct sum of simple $\mathscr Q$-modules. In that case the finitely many simple $\mathscr Q$-modules generate the large kernel as a localizing subcategory in Theorem~\ref{thm:compactreduction}.
\end{corollary}
\begin{proof}
The matrix-block argument proves fullness of $e$ on the regular locus. Conversely, if $e$ is full at a point $y$, ordinary Morita theory identifies $\mathscr A_y$ with an algebra Morita equivalent to $e\mathscr A_y e=\OO_{Y,y}$. Central localization of the affine algebras from Theorem~\ref{thm:relativeTilt} shows that $\mathscr A_y$ has finite global dimension. Thus $\OO_{Y,y}$ has finite global dimension and is regular by the local regularity criterion. This proves the support equality. Exactness of $(-)e$ proves the displayed formula for the kernel. Finite truncation triangles give the thick generation by cohomology modules, and such a module is annihilated by the ideal $\mathscr A e\mathscr A$ precisely when its $e$-part vanishes. If the support consists of finitely many closed points, the coherent quotient algebra is supported on a finite Artinian subscheme and has finitely many simple modules; every coherent module over it has a finite composition series. The asserted thick generation follows. The large kernel equality is Theorem~\ref{thm:compactreduction}, applied to the already proved bounded localization.
\end{proof}

\begin{example}[Consistency check: a finite quotient]\label{ex:nccrquotient}
Let $W$ be a smooth connected projective Calabi--Yau $n$-fold over an algebraically closed characteristic-zero field, with an effective finite group $\Gamma$ acting generically freely and preserving a nowhere vanishing volume form. Let $Y=W/\Gamma$, and suppose it is normal Gorenstein with trivial canonical bundle. The equivariant category $\B=D^b_\Gamma\Coh(W)$ is smooth proper and $n$-Calabi--Yau. The perfect pullback from the coarse quotient is fully faithful because the quotient map $q:W\to Y$ is finite and invariants are exact. It provides the compatible action, with $L=\OO_W$. For ample $H$ on $Y$, the vector bundles $q^*H^a\otimes k[\Gamma]$ for all integers $a$ compactly generate the equivariant derived category: applying equivariant Hom from the regular representation recovers the nonequivariant section test, and the ample powers detect all nonzero complexes. A finite subfamily split-generates because the smooth proper category has a compact generator. Adjoin $L$ to that subfamily to form $G$. Positive twists satisfy \eqref{eq:onesided} by Serre vanishing for vector bundles and exactness of invariants; $q^*H$ is ample. In this example the internal algebra is the coherent invariant pushforward of $\mathcal End(G)$, concentrated in degree zero. It is torsion-free and generically a matrix algebra, so its center has no nontrivial global idempotent, proving the required indecomposability. The theorem recovers the familiar noncommutative resolution of the quotient, as well as bounded localization by the invariant-part functor. For categorical crepant resolutions of coarse spaces by smooth stacks, see Abuaf \cite{Abuaf}. Example~\ref{ex:kummer} computes the finite test for a singular surface of this form.
\end{example}

\section{Reconstruction from a degree-zero orbit algebra}\label{sec:tail}
The principal obstacle left by Section~\ref{sec:nccr} is the extension of the action from the polarized section to the entire ambient category. We give a second reconstruction theorem which does not assume this extension, or even a bounded t-structure on the ambient category. Its input is an ordinary central, module-finite graded orbit algebra and eventual vanishing in all nonzero cohomological degrees. The method is a derived, centrally finite version of the ample-sequence philosophy of Artin--Zhang and Polishchuk \cite{AZ,PolishchukProj}; in contrast to their abelian reconstruction setting, the input here is an enhanced triangulated category with no given heart. The theorem itself is purely categorical. In an intrinsic HMS application its hypotheses must be verified by actual Floer algebra computations; they do not follow from the section comparison of \cite{BH}.

\paragraph{Comparison with reconstruction from a tilting complex.}
In the setting of \cite[Theorem 6]{MinamotoReport}, purity of sufficiently high powers of a two-sided tilting complex, together with a cohomological bound on the complex, yields a derived equivalence involving graded tails. Graded coherence gives the bounded version. In our argument the full weight-zero endomorphism complex need not be formal. We retain only identities on the diagonal of a directed category and use the strictly positive weights to recover all morphisms after sheafification. The central map provides the scheme on which this operation takes place.

\subsection{The directed orbit and its sheafification}
Let $R$ be a standard nonnegatively graded commutative finitely generated $k$-algebra, $R_0=k$, $Y=\Proj R\ne\varnothing$, and $H=\OO_Y(1)$. Let $\B$ be a small idempotent-complete enhanced, proper category, $G$ a split-generator, and $T$ an enhanced autoequivalence with coherently chosen powers. We allow replacement of the polarization and $T$ by corresponding positive powers, so that the following eventual vanishing can be arranged to hold for every positive integer in the regraded orbit:
\begin{equation}\label{eq:tailpure}
 \Hom_{\B}(G,T^mG[q])=0\quad(m>0,\ q\ne0).
\end{equation}
Define the ordinary nonnegatively graded algebra
\begin{equation}\label{eq:tailalg}
 B_+=\bigoplus_{m\ge0}\Hom_{\B}(G,T^mG),\qquad
 ab=T^{\deg b}(a)\circ b.
\end{equation}
Here the subscript $+$ is a name for the whole nonnegative orbit algebra, including degree zero. In particular $(B_+)_0=\operatorname{End}_{\B}(G)$ in the homotopy category. Suppose there is a homogeneous unital central map $R\to B_+$, and that $B_+$ is finite as an $R$-module. The action and the finiteness are assumptions about ordinary degree-zero morphisms and multiplication, not a coherent action on $\B$.

\paragraph{Directed formality with translation.}
We record the functoriality used below. Work in categories enriched in $D(k)$, with indexed objects. For a directed category $\mathcal D$ whose Hom complexes have cohomology only in degree zero, the comparison
\[
 \mathcal D\ \longleftarrow\ \tau^{\le0}\mathcal D
 \ \longrightarrow\ H^0\mathcal D
\]
is natural for enriched functors respecting the chosen arrows, including index translations. Indeed the connective cover is lax monoidal as right adjoint to the monoidal inclusion of connective complexes. On connective complexes $H^0$ is monoidal by the K\"unneth formula, and the projection to $H^0$ respects the products. Applying these transformations to composition and the units gives the comparison, which is an equivalence on each Hom complex. On connective complexes with cohomology in degree zero the mapping spaces are discrete. Thus the comparison also carries coherent diagrams of these categories to their degree-zero diagrams.

In particular, the shift of indices $\sigma(j)=j+1$ acts on the directed category of $G_j=T^{-j}G$ below via $T^{-1}$. One can form this category by taking the full complexes in the forward direction, the unit maps on the indexed diagonal and zero in the reverse direction. Composition of allowed arrows stays in the allowed direction, with only units composing to a diagonal arrow. This construction works with the coherent powers of $T$ and does not require a strict inverse dg functor. For either arrow $u$ of the comparison the identity of restriction functors
\[
 u^*\sigma^*\simeq\sigma^*u^*
\]
follows by precomposition. Since $u^*$ is an equivalence of derived module categories, transport in either direction commutes with $\sigma^*$.

\begin{theorem}[Derived orbit-tail reconstruction]\label{thm:tail}
Under these hypotheses put $\mathscr B=\widetilde{B_+}$, the coherent $\OO_Y$-algebra obtained by homogeneous central localization and taking degree zero. There is an enhanced fully faithful functor
\[
 \mathcal S:\B\longrightarrow D_{\mathrm{qc}}(Y,\mathscr B),\qquad
 \mathcal S(G)\simeq\mathscr B,
\]
whose essential image is the compact objects. It satisfies $\mathcal S(TK)\simeq\mathcal S(K)\otimes H$ naturally, and its ind-extension is an equivalence onto the quasi-coherent derived module category. If $\B$ is homologically smooth, the compact objects are exactly the bounded coherent $\mathscr B$-complexes, so
\begin{equation}\label{eq:tailequiv}
 \boxed{\ \B\simeq D^b\Coh(Y,\mathscr B).\ }
\end{equation}
In this case $\mathscr B(V)$ has finite left and right global dimension for every affine open $V\subset Y$.
\end{theorem}
\begin{proof}
\emph{The directed category.} Put $G_j=T^{-j}G$ for $j\ge0$. In a dg model take the category $\mathcal D$ on these indexed objects with morphisms $\RHom_{\B}(G_j,G_i)$ if $j>i$, the scalar identity complex if $j=i$, and zero if $j<i$. This is a directed dg subcategory with the indicated restricted diagonal, not the full subcategory on these objects. Its cohomology is concentrated in degree zero by \eqref{eq:tailpure}. Truncating its morphism complexes in degrees at most zero and passing to degree-zero cohomology gives a zigzag of dg quasi-equivalences with the ordinary category $H^0\mathcal D$. The truncation is compatible with composition. Equivalently one can perform the construction after replacing the enhancement by a quasi-equivalent dg model. Coherent powers of $T$ identify $\Hom_{H^0\mathcal D}(j,i)$ with $(B_+)_{j-i}$ when $j>i$, with composition \eqref{eq:tailalg}.

Use the auxiliary algebra $B'=k\,1\oplus\bigoplus_{m>0}(B_+)_m$. Its inclusion in $B_+$ is an isomorphism in positive degrees. It is an $R$-subalgebra and finite as an $R$-module, since $R$ is noetherian. Its sheafification is $\mathscr B$: the difference is supported in degree zero and hence disappears upon homogeneous localization. Right modules on the ordinary directed category identify with nonnegatively graded right $B'$-modules, since a morphism from $j$ to $i$ acts by precomposition from the $i$-component to the $j$-component. This interpretation also applies to complexes of modules.

\emph{The functor and its finite tails.} For $K\in\B$ let $U_K$ be the restricted derived Yoneda module with components $\RHom_{\B}(G_j,K)$. Transport along the directed quasi-equivalences to the derived category of graded $B'$-modules, and then apply exact sheafification by central localization over $R$. This defines the enhanced exact functor $\mathcal S$. On cohomology its degree-$q$ graded module is
\begin{equation}\label{eq:tailmod}
 U_K^q=\bigoplus_{j\ge0}\Hom_{\B}(G_j,K[q]),
 \qquad H^q(\mathcal S K)=\widetilde{U_K^q}.
\end{equation}
In particular, for $K=G$, the total module $\bigoplus_q U_G^q$ is finite over $R$: in strictly positive grading it is precisely the ordinary orbit tail, while degree zero contributes only a finite-dimensional graded vector space by properness. More explicitly, the positive tail is a submodule, finite because $B_+$ is finite; the quotient is finite-dimensional. The same total finiteness holds for every $K\in\B$, because the class of such objects is thick. Indeed the long cohomology sequence of an exact triangle is a sequence of graded $R$-modules with degree-preserving structure maps (the $q$-degree of a connecting homomorphism is one), and subquotients and extensions of finite modules over the noetherian ring $R$ are finite. This also shows a uniform finite cohomological range for each fixed $K$. Consequently $\mathcal S K$ is bounded coherent.

For a fixed $i\ge0$, the cohomology of $U_{G_i}$ in grading $j>i$ is concentrated in degree zero and equals $(B_+)_{j-i}$, with its regular right action. The natural map from the representable directed module $\mathcal D(-,i)$ to $U_{G_i}$ is an isomorphism in cohomology in this entire tail. Its cone has only finitely many nonzero graded components, and sheafifies to zero. Thus
\begin{equation}\label{eq:tailfree}
 \mathcal S(G_i)\simeq\mathscr B\otimes H^{-i}.
\end{equation}
For the natural comparison with $T$, use the index translation $\sigma:j\mapsto j+1$ on the directed category, induced by $T^{-1}$. The coherent powers identify
\[
 \RHom_{\B}(G_j,TK)\simeq\RHom_{\B}(G_{j+1},K)
\]
as restricted Yoneda modules, with the right action transported along $\sigma$. By directed formality with translation, the comparison of modules is natural in $K$ after transport to the ordinary category. In graded-module notation $\sigma^*$ is $U\mapsto U(1)_{\geq0}$, where $U(1)_j=U_{j+1}$. Sheafification discards the finite initial discrepancy and identifies grading shift with tensoring by $H$. This proves the natural enhanced equivalence $\mathcal S(TK)\simeq\mathcal S(K)\otimes H$, not just an identification on cohomology. All uses of the scalar diagonal may also be made with a fixed semisimple algebra of mutually orthogonal summand projectors, as below, translated together with the indexed objects.

\emph{Full faithfulness.} For a fixed $K$, the finite graded modules $U_K^q$ and Serre's theorem give, simultaneously for all $q$ when $i\gg0$,
\[
 (U_K^q)_i\xrightarrow{\sim}H^0(Y,\widetilde{U_K^q}\otimes H^i).
\]
Only finitely many $q$ occur. The higher cohomology of all the sheaves on the right vanishes for such $i$. By \eqref{eq:tailfree}, the Hom complex from $\mathcal S G_i$ to $\mathcal S K$ is $R\Gamma(Y,\mathcal S K\otimes H^i)$. Its degree-$q$ cohomology is therefore the right side above. The comparison map induced by $\mathcal S$ is exactly the displayed section map: restrict a map $G_i\to K[q]$ to the representable module, evaluate at its identity in component $i$, and then sheafify. The representable module maps to $U_{G_i}$ by a map whose sheafification is an isomorphism, as just proved. It follows that
\[
 \Hom_{\B}(G_i,K[q])\xrightarrow{\sim}
 \Hom(\mathcal S G_i,\mathcal S K[q])\qquad(\text{all }q,\ i\gg0).
\]
For each fixed $K$, a single sufficiently large $i$ works for all $q$. The object $G_i$ split-generates $\B$ because $T$ is an autoequivalence. The class of source objects for which the comparison to $K$ is an isomorphism in every degree is thick. Hence the comparison holds for every source and target. This proves full faithfulness on all cohomology groups, equivalently enhanced full faithfulness.

\emph{The essential image.} Each free twist $\mathscr B\otimes H^{-i}$ is compact in the quasi-coherent derived module category: its Hom functor is derived global sections of the underlying complex tensored by $H^i$, which commutes with direct sums on the projective scheme. The same is then true of $\mathcal S(K)$ for $K\in\thick(G)$. All negative free twists generate the large category, because the underlying quasi-coherent complex of a nonzero module is nonzero and the negative ample powers generate $D_{\mathrm{qc}}(Y)$ (see \cite[Tag 0BQQ]{Stacks}). Thus the continuous ind-extension of the fully faithful functor on compact objects is fully faithful, and its localizing essential image contains these generators, so it is an equivalence. Its restriction is an equivalence onto the compact objects.

Finally assume $\B$ smooth. For any bounded coherent $\mathscr B$-complex $N$, the complex $R\Gamma(Y,N)$ is perfect over $k$. Under the equivalence just proved, this is the underlying complex of the module over the dg endomorphism algebra of $G$. Smoothness of the diagonal of that dg algebra implies that any such pseudo-perfect module is compact: tensor a finite construction of the diagonal from free bimodules with the module. This is the same argument as in Theorem~\ref{thm:relativeTilt}. Conversely all compact objects have bounded coherent image, already shown above. This proves \eqref{eq:tailequiv}. Restriction to an affine open is a localization of large quasi-coherent module categories and sends the global generator to its free restriction. Base change of the smooth diagonal along the induced homological epimorphism makes $\mathscr B(V)$ a smooth ordinary $k$-algebra, exactly as in the last paragraph of the proof of Theorem~\ref{thm:relativeTilt}. Hence it has finite left and right global dimension.
\end{proof}

\subsection{Recovering the original section and the NCCR}
Return to the abstract embedding \eqref{eq:p} with the prescribed polarized orbit of Section~\ref{sec:intro}, and suppose $L=i(\OO_Y)$ is a summand of $G$. For the next statement choose the common positive regrading sufficiently large that $R_m=H^0(Y,H^m)$ for every $m>0$ (the original homogeneous ring and its section ring agree in high degrees) and $H^q(Y,H^m)=0$ for $m>0,q>0$. The notation $T,H,R$ refers to the regraded data. We assume the prescribed comparison $i(H^{-j})\simeq T^{-j}L$ identifies the directed orbit morphisms, with their product and translations, with the sections of powers of $H$. This is only a compatibility on the specified orbit, not on all objects. Write $e_0$ for the projector to $L$ in $(B_+)_0$; assume that the corner of the central map satisfies
\begin{equation}\label{eq:cornerorbit}
 R_m\xrightarrow{r\mapsto e_0r e_0} e_0(B_+)_m e_0
 =\Hom_{\B}(L,T^mL)
\end{equation}
with exactly the prescribed orbit identification, for every $m>0$. In particular it is an isomorphism. If $G=L$, take $e_0=1$.

\begin{theorem}[Central finite-tail criterion for polarized reconstruction]\label{thm:tailnccr}
Assume the hypotheses of Theorem~\ref{thm:tail}, smoothness of $\B$, the embedding \eqref{eq:p}, and the preceding corner compatibility. Let $e$ be the sheafified degree-zero projector in $\mathscr B$. Then
\[
 e\mathscr B e=\OO_Y,\qquad \mathcal S(L)=e\mathscr B,
 \qquad p(K)\simeq(\mathcal S K)e
\]
naturally. Moreover $\mathcal S i(E)\simeq E\otimes^{\mathbf L} e\mathscr B$ for perfect $E$. In particular $\B$ acquires a coherent $\Perf(Y)$-action by transport of tensor product, which extends the prescribed embedding and takes $H$ to $T$. There is actual bounded localization
\[
 \B/\ker p\simeq \Db(Y).
\]
If $Y$ is geometrically integral, normal, Gorenstein of dimension $n$ with $\omega_Y\simeq\OO_Y$, and $\B$ is indecomposable $n$-Calabi--Yau, this coherent algebra is the NCCR of Theorem~\ref{thm:nccr}:
\begin{equation}\label{eq:tailnccr}
 \boxed{\ \mathscr B\simeq\mathcal End_Y(\mathscr B e),\qquad
 \B\simeq D^b\Coh(Y,\mathcal End_Y(\mathscr B e)).\ }
\end{equation}
Its exceptional quotient algebra has support exactly $\Sing(Y)$, and the kernel is described in Corollary~\ref{cor:nccrkernel}. No full-category coherent action is an input of this theorem.
\end{theorem}
\begin{proof}
In the directed construction use $k e_0\oplus k(1-e_0)$ in place of the scalar identity on each diagonal, omitting a zero summand. Choose a dg model in which the direct sum and its projectors are actual degree-zero closed morphisms. The diagonal is still concentrated in degree zero, and the proof of Theorem~\ref{thm:tail} is unchanged: the modified graded auxiliary algebra is finite over $R$, has the same sheafification, and the representable directed modules still sheafify to the free twists. Restricting a Yoneda module to the projector summands in each degree gives precisely the derived orbit modules $\RHom_{\B}(T^{-j}L,K)$. This operation is exact since the projectors split and commutes with central localization. The corner identification \eqref{eq:cornerorbit} gives $e\mathscr B e=\OO_Y$ after sheafification. Projection to $L$ in the target of the representable module gives $\mathcal S(L)=e\mathscr B$.

By the enhanced adjunction in \eqref{eq:p}, the restricted module at the $L$-summands identifies naturally with the derived section module $j\mapsto\RHom_Y(H^{-j},pK)$ and its multiplication by sections, using the assumed identification of the directed orbit. To be explicit, the directed category of the $H^{-j}$ with only scalar diagonal is quasi-equivalent to its ordinary cohomology category by the same nonpositive truncation argument; the identification under $i$ is compatible with these quasi-equivalences. Derived sheafification of the graded derived-section module of a bounded coherent complex is that complex: one may use the natural evaluation map on each standard affine chart, or an injective resolution, and check the map on cohomology by Serre vanishing and the recovery of a coherent sheaf from its section module in high degrees. This is a natural derived identification, not merely an equality of the dimensions of cohomology. It gives $(\mathcal S K)e\simeq pK$.

For any perfect $E$ and any $K\in\B$, derived tensor--Hom adjunction gives
\[
 \RHom_{Y,\mathscr B}(E\otimes^{\mathbf L}_{\OO_Y} e\mathscr B,\mathcal S K)
 \simeq\RHom_Y(E,(\mathcal S K)e)
 \simeq\RHom_{\B}(iE,K).
\]
Both objects are in the bounded coherent category; by the equivalence of Theorem~\ref{thm:tail} and Yoneda, $\mathcal S i(E)\simeq E\otimes^{\mathbf L}_{\OO_Y}e\mathscr B$ naturally. Transfer the ordinary $\Perf(Y)$-action along $\mathcal S$. It agrees with $T$ on $H$ by Theorem~\ref{thm:tail}. The restriction functor is the exact corner functor on the standard heart, so Theorem~\ref{thm:localization} yields the bounded localization. Under the extra Calabi--Yau hypotheses the newly constructed action satisfies all assumptions of Theorem~\ref{thm:nccr}, since \eqref{eq:tailpure} implies its positive-twist vanishing. Its relative endomorphism algebra is $\mathscr B$ (the image of $G$ is the free right module). Therefore that theorem identifies the algebra and its exceptional quotient as claimed.
\end{proof}

\begin{corollary}[An equivalence of the two polarized criteria]\label{cor:tailequivcriteria}
Let $Y$ be a geometrically integral normal projective Gorenstein $n$-fold with $\omega_Y\simeq\OO_Y$, and let $\B$ be smooth, proper and indecomposable $n$-Calabi--Yau. Fix the enhanced fully faithful embedding \eqref{eq:p}, an ample line bundle $H$, an enhanced autoequivalence $T$ with coherent powers, and a split-generator $G$ containing $L=i(\OO_Y)$ as a direct summand. Assume only the prescribed comparison $i(H^a)\simeq T^aL$ for all integers $a$, compatible with translation and with multiplication by sections between these objects. In particular, neither an action on all of $\B$ nor a central, module-finite orbit algebra is assumed. The existence of a positive regrading of $(H,T)$ for which (1) holds is equivalent to the existence of a positive regrading for which (2) holds. When they hold, both can be realized after a further common positive regrading:
\begin{enumerate}
\item A compatible coherent $\Perf(Y)$-action extending $i$ and identifying $H\cdot(-)$ with $T$ compatibly with the prescribed orbit, and eventual positive-degree vanishing \eqref{eq:onesided} for $G$.
\item There is a single $m_0$ such that $\Hom_{\B}(G,T^mG[q])=0$ for $m\geq m_0$ and every $q\ne0$. In addition there is a unital central graded map from the section ring to the ordinary orbit algebra making it a finite module and satisfying the prescribed corner comparison \eqref{eq:cornerorbit}.
\end{enumerate}
\end{corollary}
\begin{proof}
For (2) to (1), pass to a sufficiently high Veronese so that the section ring is standard graded, all strictly positive weights satisfy \eqref{eq:tailpure}, and the directed comparison has the form used in Section~\ref{sec:tail}. Finiteness persists on passing to the Veronese, since the corresponding graded summands of a finite module are finite over the Veronese ring. Theorem~\ref{thm:tailnccr} applies to these regraded data. For the other implication, Theorem~\ref{thm:nccr} shows that the internal algebra is ordinary coherent, and gives eventual two-sided vanishing. The module action of the symmetric monoidal perfect category produces the central graded map by evaluating sections of powers of $H$ on $G$. The projection formula identifies the whole nonnegative ordinary orbit algebra with the section module of the ordinary coherent internal algebra, with its multiplication. This module is finite by Serre's theorem, and its corner is the prescribed section ring. Regrade to arrange the required vanishing in every positive grading. All identifications are compatible with the central map.
\end{proof}

\section{Finite Koszul certificates for polarized reconstruction}\label{sec:koszul}
The finite-generation condition in Section~\ref{sec:tail} can be replaced by one finite calculation, once its purity and central-map hypotheses are in place. We also give a separate descent criterion in the category of endofunctors. The latter explains precisely what an all-length twisted closed--open construction would have to establish, and reduces the one-sided vanishing test of Section~\ref{sec:nccr} to a finite initial window. Neither construction presumes a geometric mirror. The two criteria have different inputs; in particular the first does not require a coherent natural-transformation action, and the second does not assume two-sided purity of the generator orbit.

\subsection{A single finite Koszul test for central finiteness}
Keep the notation and hypotheses of \eqref{eq:tailpure}--\eqref{eq:tailalg}, except that module-finiteness of $B_+$ over $R$ is not assumed. Write $B_m=\Hom_{\B}(G,T^mG)$ for $m\geq0$. Let $s_1,\ldots,s_r\in R_1$ have no common zero on $Y=\Proj R$, and write the same symbols for their images in $B_1$. Such a list of length $r=n+1$ exists over an infinite field when $\dim Y=n$, by linear homogeneous Noether normalization (or successive general hyperplane cuts). For an arbitrary such list, the ideal $(s_1,\ldots,s_r)$ contains a power of the irrelevant ideal, and $R/(s_1,\ldots,s_r)$ is finite-dimensional over $k$.

For each integer $m$ form the finite complex of objects
\begin{equation}\label{eq:koszulOrbit}
 T^{m-r}G\otimes\bigwedge^r k^r\longrightarrow
 T^{m-r+1}G\otimes\bigwedge^{r-1}k^r\longrightarrow\cdots\longrightarrow
 T^{m-1}G\otimes k^r\longrightarrow T^mG.
\end{equation}
Its differential is the alternating Koszul differential, using $T^a(s_j):T^aG\to T^{a+1}G$ on a summand. The rightmost term is in degree zero. To define its total object $K_m$, use the directed dg category on the finitely many indicated powers: the forward Hom complexes have cohomology only in degree zero, the diagonal is restricted to scalar identities, and the backward complexes are zero. Nonpositive truncation and passage to $H^0$ give a zigzag of quasi-equivalences to the ordinary directed category, as in Theorem~\ref{thm:tail}. In that ordinary category the complex is strict, since its squared differential is zero by commutativity of the images of the $s_j$ in the orbit algebra. Its totalization in the pretriangulated envelope, followed by the exact functor to $\B$, defines $K_m$. Choosing the powers and identifications equivariantly by translation gives $K_m\simeq T^mK_0$. This construction does not assert that the $s_j$ are natural transformations on arbitrary objects.

\begin{theorem}[Single Koszul certificate]\label{thm:finitekoszul}
Assume $\B$ is proper, $G$ split-generates, and \eqref{eq:tailpure} holds for every positive integer in the chosen regrading. Assume the unital graded map $R\to Z(B_+)$, but not its module-finiteness. The following are equivalent:
\begin{enumerate}
\item $B_+$ is a finite $R$-module.
\item The orbit Koszul object $K_0$ is zero.
\item For one integer $m>r$, the following finite complex of vector spaces is exact:
\begin{equation}\label{eq:koszulVector}
0\longrightarrow B_{m-r}\longrightarrow B_{m-r+1}^{\binom r{r-1}}
\longrightarrow\cdots\longrightarrow B_{m-1}^{r}\longrightarrow B_m\longrightarrow0.
\end{equation}
The maps are the usual Koszul differentials given by the degree-one multiplications by the $s_j$.
\end{enumerate}
If these conditions hold, \eqref{eq:koszulVector} is exact for \emph{every} $m>r$. In particular one can always take $m=r+1$, and $B_+$ is generated over $k[s_1,\ldots,s_r]$ (and hence over $R$) by the finitely many components $B_0,\ldots,B_r$.
\end{theorem}
\begin{proof}
For $m>r$, applying $\RHom_{\B}(G,-)$ to the finite filtration of $K_m$ by its terms gives a spectral sequence. All the terms in \eqref{eq:koszulOrbit} are strictly positive translates of $G$. Their derived Hom from $G$ is concentrated in degree zero by \eqref{eq:tailpure}. The spectral sequence therefore has a single row, with $d_1$ the differential of \eqref{eq:koszulVector}. It follows that the finite vector-space complex is exact if and only if $\RHom_{\B}(G,K_m)$ is acyclic. Since $G$ is a split-generator, this is equivalent to $K_m=0$, hence to $K_0=0$.

If $B_+$ is finite over the noetherian algebra $R$, all homology modules of its graded Koszul complex on the $s_j$ are finite over $R$ and annihilated by $(s_1,\ldots,s_r)$; the latter follows from the standard Koszul homotopies. They are therefore finite-dimensional over $k$, and their homogeneous pieces vanish for all sufficiently high weights. In particular \eqref{eq:koszulVector} is exact for some $m>r$. Conversely, if $K_0=0$, every $K_m$ is zero. The equivalence above gives exactness for all $m>r$, including surjectivity of the last differential. Thus $B_m=\sum_j s_j B_{m-1}$ for every $m>r$. Induction on $m$, and properness in the finitely many initial degrees, give finite generation by $\bigoplus_{m=0}^r B_m$. Centrality identifies this multiplication with the prescribed $R$-module structure (either convention for left and right is equivalent). This proves all assertions.
\end{proof}

\begin{corollary}[A five-weight certificate in dimension three]\label{cor:fiveweights}
Under the hypotheses of Theorem~\ref{thm:finitekoszul}, if $\dim Y=3$ and $k$ is infinite, choose four linear parameters $s_1,s_2,s_3,s_4$ with no common zero. Then the module-finiteness hypothesis of Theorems~\ref{thm:tail} and \ref{thm:tailnccr} is equivalent to exactness of
\[
0\longrightarrow B_1\longrightarrow B_2^4\longrightarrow B_3^6
\longrightarrow B_4^4\longrightarrow B_5\longrightarrow0.
\]
In the setting of Theorem~\ref{thm:tailnccr}, this exactness, the central-map compatibility, positive-orbit purity and the other stated hypotheses imply its reconstruction conclusions; the NCCR conclusion uses the additional Calabi--Yau and normal Gorenstein hypotheses. One can check the displayed complex by computing the ranks of its four maps, including injectivity and surjectivity at the two ends. The weight is measured \emph{after} the common positive regrading needed for purity.
\end{corollary}
\begin{remark}
The test uses the maps, including the intermediate ranks. The Euler characteristic records only the alternating sum of the dimensions of the homology groups. The next proposition separates the implication needed to prove finite generation from the converse in Theorem~\ref{thm:finitekoszul}.
\end{remark}

\begin{proposition}[A sufficient condition using only finitely many pure weights]\label{prop:finitepure}
Keep the hypotheses on $R$, the sections, $\B$, $G$ and $T$ of Theorem~\ref{thm:finitekoszul}. Replace purity by
\[
 \Hom_{\B}(G,T^jG[q])=0\qquad (1\le j\le r+1,\ q\ne0).
\]
Suppose the complex \eqref{eq:koszulVector} is exact at weight $m=r+1$. Then
\[
 \Hom_{\B}(G,T^mG[q])=0\quad(m>0,\ q>0),\qquad
 B_m=\sum_{i=1}^r s_i B_{m-1}\quad(m>r).
\]
In particular $B_+$ is finite over $R$. For this implication we drop centrality and require only that the given graded homomorphism $R\to B_+$ be unital, provided we use left modules. To check centrality in addition, it suffices to check that the images of generators of $R_1$ commute with $B_0,\ldots,B_r$.
\end{proposition}
\begin{proof}
The construction of $K_m$ uses only forward differences between $1$ and $r$. Commutativity of the images of the sections with one another suffices for its differential to square to zero. At $m=r+1$, the single-row argument in Theorem~\ref{thm:finitekoszul} applies, so $K_{r+1}=0$. Translation gives $K_m=0$ for every $m$.

Write $V_j^q=\Hom_{\B}(G,T^jG[q])$. The filtration after applying $\RHom(G,-)$ gives
\[
 E_1^{-a,q}=V_{m-a}^q\otimes\bigwedge^a k^r
 \ \Longrightarrow\ 0,\qquad 0\le a\le r.
\]
For $m\ge r+2$ assume positive-degree vanishing at the preceding $r$ weights. For $q>0$ no differential leaves $(0,q)$ and every possible source $(-b,q+b-1)$ vanishes. Hence $V_m^q=0$, proving the assertion by induction. At $(0,0)$ the sources for $b\ge2$ also vanish, so $E_2^{0,0}=0$. The incoming $d_1$ is left multiplication by the sections by \eqref{eq:tailalg}. This proves the asserted equality, including the initial case by exactness. Induction now generates $B_+$ from $B_0,\ldots,B_r$ over $k[s_1,\ldots,s_r]$. Since the image of $R$ is commutative and $R$ is standard graded, the stated commutation tests imply centrality.
\end{proof}
The argument gives no negative-degree vanishing beyond the initial window. For $q<0$ an incoming differential can have a source in row zero. Thus Theorem~\ref{thm:tail} still requires its two-sided purity hypothesis.

\begin{example}[The four weights of a Kummer surface]\label{ex:kummer}
Work over $\CC$. Let $W=E_1\times E_2$ be a product of elliptic curves and let $\Gamma=\{1,-1\}$ act by simultaneous inversion. Write $q:W\to Y=W/\Gamma$. The sixteen fixed points give ordinary double points, since the local action is scalar $-1$ in dimension two. The invariant volume form trivializes the dualizing sheaf. The product of the two double covers of $\mathbb P^1$ factors through a finite map $\pi:Y\to X=\mathbb P^1\times\mathbb P^1$. Put $D=\pi^*\OO_X(1,1)$, $P=q^*D$, and choose
\[
 H=D^3,\qquad T=(-)\otimes P^3,\qquad
 G=\bigoplus_{a=0}^2 P^a\otimes k[\Gamma]
 \quad\text{in }D^b_\Gamma\Coh(W).
\]
Here $k=\CC$. The summand for $a=0$ contains the trivial representation $L$. Three sections of $\OO_X(1,1)$ with no common zero pull back to a Koszul complex expressing any one end of a window of four consecutive powers of $P$ in terms of the other three. Tensoring by the regular representation and iterating in both directions shows that $G$ generates by Example~\ref{ex:nccrquotient}.

The two double covers have anti-invariant summands $\OO_{\mathbb P^1}(-2)$, so
$\pi_*\OO_Y=\OO_X\oplus\OO_X(-2,-2)$.
Thus $R_j=H^0(Y,H^j)$ consists of biforms of bidegrees $(3j,3j)$ and $(3j-2,3j-2)$ in the two summands. Multiplication of biforms of nonnegative bidegrees is surjective on the tensor product of their spaces of sections. Using one factor from the second summand and the rest from the first proves generation of $R$ in degree one. The central map acts by scalar sections.

For $j\ge1$, a block from $a$ to $b$ involves $P^t$ with $t=3j+b-a\ge1$. On each elliptic factor the corresponding line bundle has degree $2t$, so $h^0(W,P^t)=4t^2$ and higher cohomology vanishes. Equivariant Hom between the two regular factors gives two copies of this vector space after forgetting the action, by the regular representation identity. Thus the orbit is pure and
\[
 \dim B_j=8\sum_{a,b=0}^2(3j+b-a)^2=648j^2+96.
\]
Choose three sections of $\OO_X(3,3)$ with no common zero and pull them back. The weight-four test has dimensions
\[
 0\longrightarrow k^{744}\longrightarrow k^{8064}
 \longrightarrow k^{17784}\longrightarrow k^{10464}\longrightarrow0.
\]
To see exactness, tensor the pulled-back Koszul complex on $W$ by the block factors $P^{b-a+12}$ and the endomorphisms of the regular representation. All terms are acyclic for global sections by the preceding calculation, and invariants are exact. Hence the three maps have ranks $744$, $7320$ and $10464$. In particular $B_0,\ldots,B_3$ generate over $R$. With $e$ the projector to $L$, Theorem~\ref{thm:tailnccr} gives the algebra
\[
 \widetilde{B_+}\simeq\mathcal End_Y\!\left(
 \bigoplus_{a=0}^2 D^a\otimes q_*\OO_W\right),
\]
since $\widetilde{B_+}e=pG=(q_*G)^\Gamma$. Its exceptional quotient is supported at the sixteen nodes.
\end{example}

\subsection{Coherent lifting and a finite descent test in the category of kernels}
There is another approach if all-length closed--open maps are available. Let $\mathcal F$ denote the enhanced category of exact $k$-linear endofunctors of $\B$ (with derived natural transformations); for smooth proper $\B$ one may equivalently work with perfect bimodules representing these functors. Composition is its monoidal operation, exact in each variable. Denote
\[
 D^q_j=\Hom_{\mathcal F}(\operatorname{Id},T^j[q]),\qquad j\in\ZZ,
\]
where $[q]$ is the cohomological shift of an endofunctor, not an iteration. Suppose there are $k$-linear maps $\eta_j:R_j\to D_j^0$ for $j\geq0$, sending the unit to the identity and preserving the horizontal, graded composition product. Require in addition that $\eta_j(s)$ commutes with $T$ in the homotopy category of functors, i.e. the transformations $T\eta_j(s)$ and $\eta_j(s)T$ agree after the chosen power identifications. This implies commutation with all powers. In Floer terminology this is an equivariance and product hypothesis for the \emph{full}, not length-zero, twisted closed--open map. Finally assume
\begin{equation}\label{eq:negativeHH}
 D^q_j=0\quad(q<0,\ j\geq0).
\end{equation}

\begin{lemma}[Coherent graded action before descent]\label{lem:gradedlift}
Under these hypotheses there is an exact enhanced monoidal functor
\begin{equation}\label{eq:gradedaction}
 \Perf^{\mathrm{gr}}(R)\longrightarrow\mathcal F,
 \qquad R(a)\longmapsto T^a,
\end{equation}
whose maps on homogeneous degree-zero morphisms between the free shifts are induced by $\eta$. Here $R(a)_j=R_{a+j}$, and $\Perf^{\mathrm{gr}}(R)$ consists of bounded complexes of finite graded projectives with grading-preserving maps. In particular, it acts on $\B$.
\end{lemma}
\begin{proof}
Let $\mathcal C_R$ be the ordinary $k$-linear category of indexed free shifts $R(a)$, $a\in\ZZ$, with Hom space $R_{b-a}$ for $a\leq b$ and zero for $a>b$. Tensor product adds the indices and multiplies homogeneous elements. Regard it as enriched over degree-zero complexes.

We describe a directed enriched category $\mathcal C_T$ on the indexed powers $T^a$. For $a\leq b$ take the connective cover $\tau^{\leq0}\RHom_{\mathcal F}(T^a,T^b)$ (cohomological convention), and take the zero complex for $a>b$. All enrichments in this construction are over $D(k)$. The inclusion $D^{\leq0}(k)\hookrightarrow D(k)$ is monoidal, so its right adjoint $\tau^{\leq0}$ is lax monoidal. For each operation on the allowed mapping objects the tensor product of the connective covers is connective. Adjunction identifies the space of lifts of the operation to the target cover with a contractible space over the given operation. The same adjunction applies to the diagrams of operations, including interchange. In particular both vertical and horizontal composition restrict coherently to these mapping objects. More explicitly, composites of allowed arrows have allowed direction, and tensor products of two allowed arrows do also, since the indices add. Composites with a backward arrow from a zero mapping object are zero by $k$-bilinearity. This construction uses the coherent powers of $T$ for the object-level tensor identifications; the indices are retained even if two powers happen to be isomorphic in $\mathcal F$. It defines a $k$-linear monoidal enriched category with a monoidal enriched functor to $\mathcal F$.

Translation by $T^{-a}$ identifies the cohomology of each forward mapping complex with $D^q_{b-a}$ in degrees $q\leq0$. By \eqref{eq:negativeHH}, every such complex has cohomology only in degree zero. Taking $H^0$ therefore gives an enriched equivalence with the ordinary directed monoidal category $H^0(\mathcal C_T)$; in a dg model this is the nonpositive truncation followed by passage to degree zero. Equivalently, in the connective enrichment all mapping spaces are discrete up to equivalence, so the coherent composition and tensor structure are determined by their ordinary counterparts. Translation of $\eta_{b-a}$ defines the map on each forward Hom space of $\mathcal C_R$. The product and unit assumptions give vertical composition; for horizontal composition, $T$-equivariance moves a transformation past any power of $T$, reducing the horizontal product to the prescribed graded product. This is therefore an ordinary $k$-linear monoidal functor to $H^0(\mathcal C_T)$. Inverting the enriched monoidal equivalence gives a coherent functor to $\mathcal C_T$ and hence to $\mathcal F$.

For the extension, use enriched presheaves with Day convolution \cite[Theorem 8.5.3 in the arXiv version]{Hinich}, with enriching category $D(k)$ and the associative operad. The target $\ind(\mathcal F)$ carries the tensor product extending composition by colimits in each variable. This is possible because composition is separately exact, and $\mathcal F$ embeds monoidally as the compact objects. The enriched Yoneda extension of our functor takes a right module $M$ to the derived coend
\[
 \int^{a\in\mathcal C_R} M(a)\otimes_k T^a
 \quad\text{in }\ind(\mathcal F).
\]
The monoidal universal property supplies a coherent lax monoidal extension. Its tensor comparison is an equivalence on representables, since their convolution is represented by the sum of the indices. Both sides preserve colimits in each variable and are $D(k)$-linear, hence the comparison is an equivalence everywhere. The unit is represented by $R(0)$. This gives a strong associative monoidal functor, with no symmetry required of composition.

The enriched presheaves here are derived graded $R$-modules, with the representable at $a$ corresponding to $R(a)$ by evaluation in weight $-a$. Convolution agrees with graded derived tensor product because the two separately cocontinuous operations agree on the representables with their multiplication maps. Compact presheaves are the thick closure of these shifts. Their images lie in $\mathcal F$, which is stable and idempotent complete since these properties are tested pointwise for exact endofunctors. Restricting the extension gives \eqref{eq:gradedaction}.
\end{proof}

Let $W=k^r$ and let $Q$ be the image under \eqref{eq:gradedaction} of the graded Koszul complex
\[
 K(s)=\bigl[ R(-r)\otimes\bigwedge^rW\to\cdots\to R(-1)\otimes W\to R\bigr].
\]
It is an exact endofunctor (an object of $\mathcal F$), though it need not be the zero endofunctor. We call $Q$ the descent obstruction. Its definition uses the coherently lifted transformations; an arbitrarily chosen convolution of a complex in a triangulated homotopy category would not suffice.

\begin{theorem}[Finite descent criterion]\label{thm:descentkoszul}
Assume the hypotheses of Lemma~\ref{lem:gradedlift}, and that $s_1,\ldots,s_r$ have no common zero on $Y$. The action \eqref{eq:gradedaction} factors through an enhanced $\Perf(Y)$-action with $H$ acting by $T$ if and only if $Q=0$. Equivalently, for any split-generator $G$ of $\B$, it suffices that $Q(G)=0$. There is also an equivalent finite test using only morphisms of endofunctors:
\begin{equation}\label{eq:closedtest}
 \Hom_{\mathcal F}(T^{-a},Q[q])=0
 \quad(0\le a\le r,\ q\in\ZZ).
\end{equation}
For smooth proper $\B$ these groups are finite-dimensional and only finitely many degrees can be nonzero, since the objects involved are perfect kernels. This is a finite categorical criterion; it does not supply an effective degree bound or a numerical algorithm in the absence of an explicit enhanced model. If the data extend the prescribed graded section orbit of $L=i(\OO_Y)$ in the abstract embedding setup of Section~\ref{sec:intro}, the descended action satisfies $E\cdot L\simeq i(E)$ for perfect $E$.
\end{theorem}
\begin{proof}
Sheafification of graded perfect complexes gives the monoidal localization
\[
 \bigl(\Perf^{\mathrm{gr}}(R)/\Perf^{\mathrm{gr}}_{R_+}(R)\bigr)^\natural\simeq\Perf(Y),
\]
where the kernel consists of perfect complexes supported at the irrelevant closed subset. Indeed graded modules are quasi-coherent modules on $[\operatorname{Spec}R/\mathbb G_m]$, and the complement of the irrelevant locus has quotient $Y$ for a standard graded ring. Derived restriction is the quasi-coherent localization at this open; the graded version of compact localization \cite{TT,Neeman} gives the displayed identification up to retracts. One can also obtain it from the graded derived category and the usual homogeneous affine cover $D_+(s_j)$. Its kernel on the large category is generated by the graded Koszul complexes and their twists: an object right-orthogonal to those complexes is local for the Cech localization on the complement. This is the usual Koszul description of localization with support, with grading shifts retained as generators.

For clarity, the small kernel is the thick tensor ideal generated by $K(s)$. If a graded perfect complex $P$ restricts to zero, it is zero after homogeneous localization at each $s_j$. Because $P$ is perfect, a sufficiently high power of the multiplication by each $s_j$ on $P$ is null in the derived category (localize the graded endomorphism group of $P$). The cone of this null multiplication contains a shift and twist of $P$ as a summand. Iterating for the $r$ elements shows that $P$ is a retract of a shift and twist of its tensor product with the Koszul complex on suitable powers of the $s_j$. The cone of a power of $s_j$ belongs, by the octahedral axiom, to the thick category generated by twists of the cone of $s_j$. Tensoring these constructions for all $j$ proves the assertion about the ideal. Conversely $K(s)$ sheafifies to zero because the sections have no common zero.

It follows that a monoidal exact functor out of the graded perfect category factors through the indicated localization exactly when it kills $K(s)$. The target is idempotent complete, so it extends to the completion; the monoidal structures descend by the tensor-ideal property. This proves the first assertion. Since $Q$ is exact, vanishing on $G$ is equivalent to vanishing on $\thick(G)=\B$. Also $Q$ belongs to the thick category in $\mathcal F$ generated by $T^{-r},\ldots,T^0$, by its finite filtration. If all the groups in \eqref{eq:closedtest} vanish, this entire thick category is left-orthogonal to $Q$ in all degrees. In particular $\Hom_{\mathcal F}(Q,Q)=0$, so $Q=0$. The converse is immediate.

For the compatibility with $i$, assume that the prescribed identification of the section orbit identifies both $T^a L$ and the maps on homogeneous degree-zero morphisms of free shifts with $i(H^a)$ and multiplication by sections. The two functors from the graded perfect category to $\B$, respectively evaluation of \eqref{eq:gradedaction} on $L$ and $i$ composed with sheafification, agree on the free shifts with their forward maps. In this comparison there is no negative-degree morphism ambiguity, since full faithfulness of $i$ identifies negative Ext between these line bundles with zero. In detail, take the full enriched subcategory on the two indexed families of images of the free shifts, and apply connective cover to every Hom complex. All objects are identified with images of line bundles, so every resulting complex is concentrated in degree zero up to equivalence. The two diagrams from $\mathcal C_R$ factor through this cover by connectivity of their source Hom objects. Their prescribed objectwise isomorphisms intertwine the maps in $H^0$, hence give an enriched natural equivalence in the cover. The enriched Yoneda extension carries this equivalence to the stable envelope. Finally, precomposition with the Verdier localization followed by idempotent completion is fully faithful on exact functors into $\B$, giving the claimed identification on $\Perf(Y)$. This gives the claimed natural compatibility.
\end{proof}

The finite test \eqref{eq:closedtest} can be expressed by a bounded spectral sequence. For fixed $a$ its $E_1$ page is
\begin{equation}\label{eq:closedSpectral}
 E_1^{p,q}=\bigwedge^{-p}W\otimes D^q_{a+p},
 \qquad -r\leq p\leq0,
\end{equation}
with the horizontal Koszul differential induced by $\eta(s_j)$, converging to $\Hom_{\mathcal F}(T^{-a},Q[p+q])$. Thus only powers from $-r$ to $r$ of the twisted endofunctor cohomology occur in these tests. Higher differentials need not vanish. If bounds $\alpha_j\leq q\leq\beta_j$ for the nonzero $D_j^q$ are known for $-r\leq j\leq r$, then for fixed $a$ it suffices to test total degrees between $\min_{-r\leq p\leq0}(p+\alpha_{a+p})$ and $\max_{-r\leq p\leq0}(p+\beta_{a+p})$, omitting zero columns. This follows directly from the finite filtration. Without the relevant bounds and differential data this is not a numerical test: in particular, the $H^0$ row or the degree-zero fixed-point Floer ring alone cannot certify descent. If $\B$ is smooth proper $n$-Calabi--Yau, the category of perfect bimodules has Serre functor $[2n]$, by the tensor product of the Serre pairings on the two factors. In this model the negative-power groups satisfy $D^q_{-j}\cong(D^{2n-q}_j)^\vee$ by Serre duality and translating by $T^j$. This reduces the groups needed on the first page to nonnegative powers, but does not determine the higher differentials.

\subsection{Finite propagation of one-sided vanishing and the NCCR test}
\begin{theorem}[Finite initial-window vanishing]\label{thm:finitewindowpositive}
Suppose that a coherent action of $\Perf(Y)$ on $\B$ is given, either directly or by Theorem~\ref{thm:descentkoszul}. Let $T=H\cdot(-)$. If $s_1,\ldots,s_r\in H^0(Y,H)$ have no common zero and $G$ satisfies
\begin{equation}\label{eq:windowpositive}
 \Hom_{\B}(G,T^jG[q])=0\quad(q>0,\ u\le j\le u+r-1)
\end{equation}
for any integer $u$, then the same vanishing holds for every $j\ge u$. In the smooth proper Calabi--Yau setting of Theorem~\ref{thm:nccr}, with $G$ containing $L$ as a summand and the prescribed action compatibility, it follows that the relative endomorphism algebra is an ordinary NCCR and all conclusions of that theorem hold. In particular, choosing $r=n+1$ linear parameters reduces the asymptotic one-sided vanishing to a test at $n+1$ consecutive weights.
\end{theorem}
\begin{proof}
The Koszul complex of these sections is zero in $\Perf(Y)$, since locally one of its generators is a unit after trivializing $H$. Acting on $T^mG$ gives a zero total object with terms \eqref{eq:koszulOrbit} for every $m$. Apply $\RHom(G,-)$ and its finite filtration spectral sequence, with column $p$ equal to the Hom from $G$ to $T^{m+p}G\otimes\bigwedge^{-p}k^r$ and $-r\le p\le0$. Suppose vanishing in all positive degrees is known at weights $m-r,\ldots,m-1$. The entries in columns $p<0$ are then zero in rows $q>0$. For $q>0$, the term $E_1^{0,q}$ has no outgoing differential; an incoming differential on page $\ell$ would come from $(-\ell,q+\ell-1)$, which is zero in its strictly positive row. Consequently $E_1^{0,q}=E_\infty^{0,q}=0$, since the total object is zero. This proves the vanishing at weight $m$ and induction proves the first assertion. In the Calabi--Yau case, the resulting eventual positive vanishing is precisely \eqref{eq:onesided}; the relative duality \eqref{eq:reldual} eliminates negative sheaf cohomology, and Theorem~\ref{thm:nccr} applies.
\end{proof}

\begin{corollary}[Finite-stage polarized NCCR criterion]\label{cor:finiteNCCR}
In the abstract embedding setup \eqref{eq:p} with the prescribed polarized orbit, assume smoothness, properness, the indecomposable $n$-Calabi--Yau property of $\B$, and the normal geometrically integral Gorenstein Calabi--Yau hypotheses on $Y$ of Theorem~\ref{thm:nccr}. Choose a split-generator containing $L$ and a common standard regrading. Assume the graded maps $\eta$, their orbit compatibility, and \eqref{eq:negativeHH}. Choose $n+1$ linear parameters (over an infinite field). If their Koszul descent test \eqref{eq:closedtest} holds and positive-degree orbit vanishing holds for $n+1$ consecutive weights, then
\[
 \B\simeq D^b\Coh(Y,\mathcal End_{\OO_Y}(M)),\qquad
 \B/\ker p\simeq\Db(Y),
\]
where $M$ is a reflexive maximal Cohen--Macaulay generator over the structure sheaf and its endomorphism algebra is an NCCR. No two-sided eventual vanishing, asymptotic module-finiteness or preexisting compatible heart is needed as an additional hypothesis. For a threefold the initial window has length four.
\end{corollary}

\section{Natural transformations and the descent obstruction}\label{sec:graph}
We now compare the full degree-zero natural-transformation algebra with the prescribed section orbit. Under a regularity condition on the orbit ring, a bijective evaluation map supplies centrality automatically. Even when this comparison is available in every degree-zero weight, the Koszul descent obstruction need not vanish.
\subsection{Evaluation rigidity and automatic centrality}

A further reduction avoids separately proving multiplication and commutation with the monodromy for a full closed--open map. Use the kernel category $\mathcal F$ of Section~\ref{sec:koszul}, a chosen enhanced autoequivalence $T$, and a nonzero object $L$. Write
\[
 R_L=\bigoplus_{j\ge0}\Hom_{\B}(L,T^jL),\qquad D^0_+=\bigoplus_{j\ge0}D_j^0.
\]
Both are graded algebras by shifted composition: for homogeneous $a,b$ of weights $j,d$, respectively, $a b=T^d(a)\circ b$. For natural transformations the same formula uses composition of functors. We use coherent identifications of powers of $T$ throughout. Let
\[
 \mathrm{ev}_{L,j}:D_j^0\longrightarrow \Hom_{\B}(L,T^jL)
\]
be evaluation.

\begin{theorem}[Evaluation rigidity]\label{thm:evalrigidity}
Assume that $R_L$ is commutative and that $\mathrm{ev}_{L,j}$ is bijective for every $j\ge0$. Suppose $R_L$ contains a degree-one nonzerodivisor $s$. Then:
\begin{enumerate}
\item evaluation is an isomorphism of graded algebras $D_+^0\simeq R_L$;
\item its inverse $\eta:R_L\to D_+^0$ is automatically equivariant, meaning $T\eta(a)=\eta(a)T$ in the homotopy category of kernels;
\item for every $G\in\B$, evaluation of $\eta$ on $G$ induces a central graded algebra homomorphism
\[
 R_L\longrightarrow Z\left(\bigoplus_{m\ge0}\Hom_{\B}(G,T^mG)\right).
\]
If a regular element exists only in degree $d>0$, the equivariance assertion holds for $T^d$; applying the theorem to the $d$th Veronese and $T^d$ gives the corresponding central action there.
\end{enumerate}
\end{theorem}
\begin{proof}
For natural transformations $\alpha:\operatorname{Id}\to T^j$, $\beta:\operatorname{Id}\to T^d$, evaluation of $T^d\alpha\circ\beta$ on $L$ is exactly $T^d(\alpha_L)\circ\beta_L$. Hence evaluation respects shifted composition and the unit, and bijectivity in all weights proves (1).

Let $\alpha=\eta(a)$ and put $b=s:L\to TL$. In the homotopy category of $\B$, naturality gives
\[
 \alpha_{TL}\circ b=T^j(b)\circ\alpha_L.
\]
Commutativity of $R_L$ implies that the right side equals $T(\alpha_L)\circ b$. Define the conjugate $\gamma(\alpha)=T^{-1}\alpha T$, using the coherent identifications of powers. It lies in $D_j^0$. The last two identities give
\[
 T\bigl(\gamma(\alpha)_L-\alpha_L\bigr)\circ b=0.
\]
In the orbit algebra this is $(\gamma(\alpha)_L-\alpha_L)s=0$. Regularity of $s$ implies that the two evaluations coincide. Injectivity in weight $j$ implies $\gamma(\alpha)=\alpha$. This proves (2), and iteration also gives commutation with all positive and negative powers. Replacing $T$ by $T^d$ proves the assertion for a regular element of degree $d$.

For a morphism $u:G\to T^mG$, naturality gives $\alpha_{T^mG}\circ u=T^j(u)\circ\alpha_G$. By equivariance $\alpha_{T^mG}=T^m(\alpha_G)$. This identity is precisely centrality for shifted composition. Evaluation is multiplicative on any object, so it gives the asserted central algebra map.
\end{proof}

\begin{corollary}[Degree-one verification of evaluation]\label{cor:degreeoneeval}
Suppose $R_L$ is a commutative standard graded algebra with $R_{L,0}=k$ and a regular element of degree one, and assume $\dim_k D_m^0=\dim_k (R_L)_m$ for every $m\ge0$. It suffices to verify that $\mathrm{ev}_{L,1}$ is surjective. Then all the hypotheses and conclusions of Theorem~\ref{thm:evalrigidity} hold.
\end{corollary}
\begin{proof}
Evaluation is a graded algebra map independently of its injectivity or surjectivity, by the first part of the proof of Theorem~\ref{thm:evalrigidity}. Its image contains the unit and, by assumption, the entire degree-one part. Since $R_L$ is generated by its degree-one part, evaluation is surjective in every weight. Equality of the finite-dimensional graded pieces gives injectivity. Theorem~\ref{thm:evalrigidity} applies.
\end{proof}

\subsection{An obstruction to recovering monodromy from the section alone}
Degree growth for iterates is related to the study of Hochschild entropy \cite{KO} and of shifting numbers for products of spherical twists on K3 surfaces \cite{Wang}. Here we track the last nonzero degree of the twisted natural-transformation complex and compare evaluation on the section with the Koszul kernel. The spherical object below is supported on an exceptional curve.

There is a sharp reason not to try to derive the full coherent action from the section comparison and cohomological monodromy alone. The next example takes place in ordinary projective Calabi--Yau geometry; it is not asserted to arise from the fixed-point Floer ring of an actual degeneration.

\begin{proposition}[Cohomologically invisible twists obstruct descent]\label{prop:invisible}
Over $\CC$, let $f:Z\to Y$ be the minimal resolution of a projective K3 surface with an ordinary double point, for instance a nodal quartic, and let $C\cong\mathbb P^1$ be the exceptional $(-2)$-curve over such a point. Let $H$ be a sufficiently ample line bundle on $Y$, $A=f^*H$, $L=\OO_Z$, $\B=D^b\Coh(Z)$ and $i=Lf^*$. Put $S=\OO_C(-1)$ (pushed forward to $Z$), and denote its spherical twist by $T_S$. For every positive integer $\ell$ define
\[
 \Phi_\ell=(-\otimes A)\circ T_S^{2\ell}.
\]
Then $i$ is fully faithful. All $\Phi_\ell$ agree on $i(\Perf(Y))$ with tensoring by $A$, and give the same entire section orbit algebra $\bigoplus_{m\ge0}\Hom(L,\Phi_\ell^mL)$, with its multiplication, as the genuine tensor autoequivalence. They also induce the same operator as tensoring by $A$ on the rational Mukai cohomology of $Z$. Nevertheless no compatible coherent $\Perf(Y)$-action on $\B$ can have $H\cdot(-)\simeq\Phi_\ell$, even after any positive regrading. In fact no split-generator $G$ can satisfy \eqref{eq:tailpure} for these autoequivalences, even in the eventual sense.
\end{proposition}
\begin{proof}
The double point is rational and the resolution crepant, so $Rf_*\OO_Z=\OO_Y$ and $Lf^*$ is fully faithful by the projection formula. The sheaf $S$ is $2$-spherical: for example the local-to-global Ext spectral sequence for the regular curve embedding, with normal bundle $\OO_C(-2)$, gives self-Ext equal to $\CC$ in degrees zero and two and zero otherwise; $Z$ has trivial canonical bundle. The spherical twist theorem of Seidel--Thomas \cite{ST} supplies an enhanced autoequivalence, the triangle $\RHom(S,K)\otimes S\to K\to T_S K$, and $T_S(S)\simeq S[-1]$.

Since $Rf_*S=0$ by the cohomology of $\OO_{\mathbb P^1}(-1)$, $\RHom(Lf^*E,S)=0$ for perfect $E$. Calabi--Yau duality gives vanishing in the opposite direction too. Thus the twist triangle is naturally the identity on the image of $i$. Also $A|_C\simeq\OO_C$, so tensoring by $A$ commutes with $T_S$ up to the natural equivalence obtained from the twist triangle. It follows that every $\Phi_\ell$ restricts to tensoring by $A$ on the image and all integer iterates of $L$ and their composition laws are unchanged. The cohomological spherical twist acts by the reflection in the Mukai vector of $S$, of square one, hence $T_S^{2\ell}$ is cohomologically the identity. On the other hand,
\begin{equation}\label{eq:drift}
 \Phi_\ell^m(S)\simeq S[-2\ell m],\qquad
 \Hom_{\B}(S,\Phi_\ell^m(S)[q])\ne0
 \quad\Longleftrightarrow\quad q=2\ell m\text{ or }2\ell m+2.
\end{equation}

If the required coherent action existed, the bounded coherent internal Hom $\underline{\Hom}_Y(S,S)$ would exist by the properness argument of Lemma~\ref{lem:relativeMorita} (which applies to any pair of compact objects). Its positive twists compute $\RHom_{\B}(S,\Phi_\ell^mS)$ by the projection formula. The cohomological degrees of the latter would lie in a fixed finite interval independent of $m\ge0$ by boundedness and the finite cohomological dimension of the projective scheme. This contradicts \eqref{eq:drift}, also along every positive arithmetic subsequence.

For the split-generator claim, suppose the positive orbit of a generator were eventually concentrated in degree zero. For each fixed pair $K,K'\in\thick(G)$, the groups $\Hom(K,\Phi_\ell^m K'[q])$ would be supported in a fixed finite interval of $q$ for all sufficiently large $m$: this assertion holds for $(G,G)$ and is preserved, in each variable separately, under finite sums, shifts, summands and triangles by the long exact sequence. As $S\in\thick(G)$, it contradicts \eqref{eq:drift}. This proves the claim.
\end{proof}

The obstruction is to extending a specified monodromy, not to the existence of a geometric action or categorical resolution for the surface: the genuine action through $Lf^*$ exists. Even the square of a spherical twist, invisible on cohomology, is visible in the unbounded drift of the cohomological degrees of its positive orbit. Thus an argument based only on the section, its coordinate ring, and numerical unipotence cannot establish the required action in the abstract categorical framework. The new tail criterion specifies additional data that can distinguish these possibilities. In an actual Fukaya category one must control exceptional branes, not just the original tropical section.

\subsection{A necessary boundedness test on the full closed-string spectrum}

\begin{proposition}[Cohomological boundedness of polarized graph orbits]\label{prop:closedboundedness}
Let $\B$ be smooth proper and let $Y$ be a projective scheme with ample line bundle $H$. Suppose there is a coherent action of $\Perf(Y)$ on $\B$ with $H$ acting by $T$. There exists a bounded coherent complex $P_{\Delta}$ on $Y$ such that for every $m\ge0$ and integer $q$,
\begin{equation}\label{eq:closedP}
 D_m^q\cong \mathbb H^q(Y,P_{\Delta}\otimes H^m).
\end{equation}
In particular the cohomological degrees $q$ for which $D_m^q\ne0$ are contained in a single finite interval independent of $m$. For each $q$ the direct sum of these groups in weights $m\ge0$ is finite over the section ring, with its action via the polarization. For $m\gg0$ its dimensions agree with the Hilbert polynomial of $\mathcal H^q(P_{\Delta})$.
\end{proposition}
\begin{proof}
The action gives an exact enhanced functor $a:\Perf(Y)\to\mathcal F$ sending $H^m$ to $T^m$. No full faithfulness of $a$ is required. By smoothness and properness of $\B$, the category of perfect kernels $\mathcal F$ is proper. The module $E\mapsto\RHom_{\mathcal F}(a(E),\operatorname{Id})$ is pseudo-perfect and so is represented by $P_{\Delta}\in\Db(Y)$, as in \eqref{eq:p}. Applying this to $H^{-m}$ and using the autoequivalence given by left composition with $T^m$ gives \eqref{eq:closedP}. Compatibility of precomposition by maps of negative powers of $H$ with multiplication by sections identifies the section-ring action. If the cohomology sheaves of $P_{\Delta}$ are in degrees $[u,v]$ and $d=\dim Y$, the hypercohomology spectral sequence puts all groups in $[u,v+d]$. Serre vanishing identifies the groups in large weights with $H^0(Y,\mathcal H^q(P_{\Delta})\otimes H^m)$, compatibly with the section-ring action. Serre finite generation and the finitely many lower weights give the module assertion and the Hilbert polynomial. 
\end{proof}

Consequently unbounded drift of the fixed-point Floer degrees, once the graph comparison is valid, is an obstruction to a polarized action. This is a necessary condition, not an asserted converse. Neither the commutative degree-zero ring nor a numerical monodromy calculation suffices to verify it.

\subsection{A strengthened K3 counterexample: full degree zero does not suffice}

Continue with the K3 resolution $f:Z\to Y$, exceptional $(-2)$-curve $C$, and spherical sheaf $S=\OO_C(-1)$ of Proposition~\ref{prop:invisible}. Let $H$ be a sufficiently ample line bundle on $Y$ with standard graded section ring $R$, let $A=f^*H$, and take
\[
 \B=\Perf(Z),\qquad L=\OO_Z,\qquad T=(-\otimes A)\circ T_S^{2\ell},\qquad \ell\ge1.
\]
The twist commutes with tensoring by $A$ since $S\otimes A\simeq S$. Its canonical map $\operatorname{Id}\to T_S$ is an isomorphism on $Lf^*\Perf(Y)$, by the orthogonality to $S$ proved in Proposition~\ref{prop:invisible}. Thus $R_L=R$ with compatible orbit composition. We may work over an algebraically closed field of characteristic zero.

\begin{theorem}[A full degree-zero comparison with nonzero descent obstruction]\label{thm:strongtwist}
For this example, for every $m\ge0$,
\[
 D_m^q=0\ (q<0),\qquad \mathrm{ev}_{L,m}:D_m^0\xrightarrow{\sim}H^0(Y,H^m).
\]
In particular all hypotheses of Lemma~\ref{lem:gradedlift} concerning degree-zero natural transformations, equivariance and negative-degree vanishing hold, by Theorem~\ref{thm:evalrigidity}. Nevertheless the action does not descend to $\Perf(Y)$. More precisely, for $r$ basepoint-free sections and their Koszul kernel $Q$,
\begin{equation}\label{eq:twistQ}
 Q(S)\simeq\bigoplus_{a=0}^{r} S[(2\ell+1)a]^{\oplus\binom ra}\ne0.
\end{equation}
Moreover for $2\ell m\ge3$,
\begin{equation}\label{eq:driftHH}
 \max\{q:D_m^q\ne0\}=2\ell m+2,
 \qquad D_m^{2\ell m+2}\cong k.
\end{equation}
Thus even the entire degree-zero natural-transformation algebra and its negative-degree vanishing leave an essential obstruction in positive closed-string degrees.
\end{theorem}
\begin{proof}
Use Fourier--Mukai kernels on $Z\times Z$. Denote by $I=\Delta_{Z*}\OO_Z$ the identity kernel and by $V=S^\vee\boxtimes S$ the kernel of the functor $E\mapsto\RHom_Z(S,E)\otimes S$. Here $S^\vee=R\mathcal Hom_Z(S,\OO_Z)$ is the derived \emph{sheaf} dual, not the global mapping complex $\RHom_Z(S,\OO_Z)$ (which is zero in this example). The spherical twist triangle is $V\to I\to K_{T_S}\to V[1]$ \cite{ST}. For a fixed $m\ge0$ and $j\ge0$ let $K_{m,j}$ be the kernel of $(-\otimes A^m)T_S^j$. Applying the twist triangle and using $T_S^{j-1}(S)\simeq S[-(j-1)]$ gives triangles, for $j\ge1$,
\begin{equation}\label{eq:iteratedtwisttriangle}
 V[-(j-1)]\longrightarrow K_{m,j-1}\longrightarrow K_{m,j}\longrightarrow V[2-j].
\end{equation}
Tensoring the output by $A^m$ does not change $V$ up to isomorphism, since $A|_C$ is trivial. By duality for the regular diagonal of the K3 surface,
\[
 \Ext^q_{Z\times Z}(I,V)\simeq \Ext_Z^{q-2}(S,S).
\]
Indeed $\Delta_Z^!V\simeq L\Delta_Z^*V[-2]\simeq(S^\vee\otimes^{\mathbf L}S)[-2]$, because the normal bundle of the diagonal has trivial determinant. Since $S$ is perfect on the smooth surface, $S^\vee\otimes^{\mathbf L}S\simeq R\mathcal Hom_Z(S,S)$. Taking derived global sections gives precisely the displayed Ext identification. Its groups are one-dimensional for $q=2,4$ and zero otherwise. It follows that the first term in \eqref{eq:iteratedtwisttriangle} has Ext from $I$ concentrated in degrees $j+1$ and $j+3$.

The kernel $K_{m,0}=\Delta_{Z*}A^m$ is a sheaf. Its negative Ext groups from $I$ vanish and its degree-zero group is $H^0(Z,A^m)$. Since $j+1\ge2$, the long exact sequence of \eqref{eq:iteratedtwisttriangle} preserves all groups in degrees $q\le0$. Therefore the successive canonical maps from $K_{m,0}$ identify its degree-zero and negative groups with those for $K_{m,j}$, for every $j$. On $L$ these canonical maps are isomorphisms, by $\RHom(S,L)=0$ and the same orthogonality for its twists. The degree-zero evaluation for $K_{m,0}$ is the usual multiplication-by-section identification. Set $j=2\ell m$ and use $f_*\OO_Z=\OO_Y$ to obtain the two assertions about $D_m^q$ and evaluation.

For the positive degrees, put $E_{m,j}^q=\Ext^q_{Z\times Z}(I,K_{m,j})$. The groups $E_{m,0}^q$ vanish for $q>4$ by Serre duality on the smooth fourfold $Z\times Z$. The same long exact sequences show inductively that $E_{m,j}^q=0$ for $q>\max(4,j+2)$. For $j\ge3$, both $E_{m,j-1}^{j+2}$ and $E_{m,j-1}^{j+3}$ vanish, so the connecting morphism is an isomorphism
\[
 E_{m,j}^{j+2}\simeq \Ext^{j+3}(I,V[-(j-1)])\simeq k.
\]
This proves \eqref{eq:driftHH}, including the exact maximal degree. It already contradicts Proposition~\ref{prop:closedboundedness} if an action descends.

We can also compute the finite descent obstruction itself. By Lemma~\ref{lem:gradedlift}, its evaluation on $S$ has the Koszul filtration with graded pieces $T^{-a}S[a]\otimes\bigwedge^a k^r$, for $0\le a\le r$, added in increasing order of $a$. Since $T^{-a}S\simeq S[2\ell a]$, these pieces are $S[(2\ell+1)a]^{\oplus\binom ra}$. Every possible extension from the piece for $a$ to an earlier piece for $b<a$ shifted by $[1]$ vanishes: it is a sum of copies of $\Ext_Z^{(2\ell+1)(b-a)+1}(S,S)$, whose degree is negative. Inductively the filtration triangles split, proving \eqref{eq:twistQ}. Since $S\ne0$, $Q\ne0$. Theorem~\ref{thm:descentkoszul} then rules out descent.
\end{proof}

\begin{remark}[Implications for intrinsic HMS]
Theorem~\ref{thm:strongtwist} strengthens the section-orbit example of Proposition~\ref{prop:invisible}: even degree-zero \emph{full} natural transformations, with negative-degree vanishing and automatic centrality, do not imply a polarized action. The example is an algebraic autoequivalence on a K3 resolution, not a claim that the actual symplectic monodromy of a Calabi--Yau degeneration has this behavior. Conversely, if the actual fixed-point Floer cohomology has an independently proved uniform degree bound and the graph comparison holds, it cannot have the hidden twist spectrum \eqref{eq:driftHH}. This provides an explicit high-degree obstruction to check in geometric monodromy problems. It does not prove that boundedness alone forces $Q=0$.
\end{remark}

\section{Rigidity and geometric recognition}\label{sec:rigid}
The first result assumes a geometric realization of the ambient category. The final result in this section constructs such a realization in dimension three from a reconstructed NCCR.

\begin{theorem}[Finite-window recognition of a contraction]\label{thm:window}
Let $k$ be algebraically closed of characteristic zero, $Y,Z$ integral projective $n$-folds, $Z$ smooth, and $H$ a very ample line bundle on $Y$. Suppose there is an enhanced fully faithful $k$-linear functor $F:\Perf(Y)\to\Perf(Z)$. If $n+2$ consecutive objects
\[
 F(H^a),F(H^{a+1}),\ldots,F(H^{a+n+1})
\]
are line bundles up to a common shift, then there is a projective birational morphism $f:Z\to Y$ and a line bundle $M$ on $Z$ such that, up to that shift,
\[
 F\simeq M\otimes Lf^*,\qquad Rf_*\OO_Z\simeq\OO_Y.
\]
In particular $Y$ is normal with rational singularities. If $Y$ and $Z$ have trivial canonical bundles (with $Y$ Gorenstein), the morphism is crepant. If, in addition to these canonical-bundle hypotheses, $Y$ is smooth, then $f$ is an isomorphism.
\end{theorem}
\begin{proof}
Remove the common shift. Choose an $(n+1)$-dimensional subspace $W\subset H^0(Y,H)$ whose sections have no common zero, possible over the infinite field. The associated exact Koszul complex on $Y$ has $n+2$ consecutive powers of $H$. Apply $F$ at the indicated window. All terms are sums of line bundles in degree zero; their negative Ext groups vanish, so the enhanced totalization agrees with the ordinary complex of these bundles. Its vanishing makes this complex exact. Being bounded and locally free, it is also fiberwise exact. At each fiber the ranks of its successive differentials are determined by exactness and the binomial dimensions of its terms; they are all positive. Writing $E_j=F(H^j)$ and $\mu_j:W\otimes E_j\to E_{j+1}$ for the family of multiplication maps, the corresponding Koszul differential is zero on a fiber if the whole family $\mu_j$ is zero there. Consequently every $\mu_j$ in the window is surjective as a map of sheaves onto a line bundle.

The resulting generating families define maps $g_j:Z\to\mathbb P(W^\vee)$ and canonical identifications of $E_{j+1}\otimes E_j^{-1}$ with $g_j^*\OO(1)$, using the quotient of $W\otimes\OO_Z$. Commutativity of multiplication of pairs of sections in the source gives $F(s_{j+1})F(t_j)=F(t_{j+1})F(s_j)$, where $s_j$ denotes multiplication by $s\in W$ on $H^j$. At every point of $Z$ the two consecutive nonzero families of section values are proportional. Thus $g_j=g_{j+1}$ (equality on closed points suffices since $Z$ is reduced), and all these ratios are the pullback $A=g^*\OO(1)$ for the common $g$. Choose the identifications recursively, using the generating maps, so that the adjacent multiplication maps from $W$ are precisely those for the same basepoint-free family on $A$.

Now shift the Koszul window one step forward. Its first $n+1$ terms are known, and their internal differentials are those for the corresponding Koszul complex on $Z$ associated to $W\otimes\OO_Z\twoheadrightarrow A$. The totalization of the full image complex is zero. The last object, which is not yet known to be a sheaf, is therefore the totalization of the preceding truncated complex with its rightmost term placed in degree zero: this follows from the triangle for the last-term subcomplex and its quotient. The known truncated complex is exact except for its rightmost cokernel, the next line bundle in the Koszul complex for $A$. Hence $E_{a+n+2}$ is a line bundle in degree zero. Applying the fiberwise exactness argument to the new full window now gives a generating family on its last adjacent pair; commutativity with the preceding pair identifies it with the same pullback family on $A$. This completes the induction without assuming beforehand that the new object is a bundle. For $n=0$, the Koszul complex consists of an isomorphism and the same conclusion is immediate. Thus $F(H^j)$ is a line bundle for all $j\gg0$.

By enhanced kernel representation \cite{Toen,BNP}, the ind-extension of $F$ is represented by a quasi-coherent kernel $\mathcal P$ on $Y\times Z$ with transform $Rp_{Z*}(Lp_Y^*(-)\otimes^{\mathbf L}\mathcal P)$. To see bounded coherence, test against perfect external products: for perfect $E$ on $Y$ and $E'$ on $Z$, the mapping complex from $E\boxtimes E'$ into $\mathcal P$ is $\RHom_Z(E',F(E^\vee))$, which is perfect over $k$. The perfect external products split-generate $\Perf(Y\times Z)$, so the pseudo-perfect criterion on this projective product gives $\mathcal P\in\Db(Y\times Z)$. For a closed point $z\in Z$, its derived fiber $\mathcal P_z$ is bounded coherent because $Z$ is smooth. Derived base change gives $R\Gamma(Y,\mathcal P_z\otimes H^j)\simeq k[0]$ for all sufficiently large $j$. Serre vanishing and global generation force $\mathcal P_z$ to be a degree-zero coherent sheaf with Hilbert polynomial one, hence the length-one sheaf of a point.

The complex $\mathcal P$ is relatively perfect over $Z$: the projection is flat of finite type, and the regular base has finite local global dimension, so a bounded coherent complex has finite relative Tor-amplitude. The fiberwise Tor-amplitude criterion now makes $\mathcal P$ a coherent sheaf flat over $Z$, since all closed derived fibers are concentrated in degree zero. Here it suffices to check closed fibers: the relative amplitude-$[0,0]$ locus is open and every nonempty closed subset of $Y\times Z$ has a closed point lying over a closed point of $Z$. Let $X\subset Y\times Z$ be the closed subscheme defined by the annihilator of this sheaf. By Nakayama's lemma its fibers have support a single point at every closed $z$. Properness and upper semicontinuity of fiber dimension imply that the projection $q:X\to Z$ is quasi-finite, hence finite. Its finite pushforward $q_*\mathcal P$ is a flat coherent module with one-dimensional fibers, thus a line bundle $M$. The faithful action of $q_*\OO_X$ on $M$ embeds $q_*\OO_X$ into $\mathcal End_Z(M)=\OO_Z$. The composite of the structural map $\OO_Z\to q_*\OO_X$ with this embedding is the identity, so both are isomorphisms. Thus $X\simeq Z$ and its inclusion into $Y\times Z$ is the graph of a morphism $f:Z\to Y$, with $\mathcal P$ the graph pushforward of $M$. Consequently $F(E)\simeq M\otimes Lf^*E$ naturally in the enhancement.

Full faithfulness of $Lf^*$ implies $\OO_Y\to Rf_*\OO_Z$ is an isomorphism, by adjunction, projection formula and testing the cone against all perfect objects. The equality of degree-zero sheaves implies surjectivity of $f$ and, because both varieties are integral of equal dimension, equality of their function fields. Normality of $Y$ follows from proper birationality with $f_*\OO_Z=\OO_Y$ and normality of $Z$. The vanishing of higher direct images gives rational singularities. If both canonical bundles are trivial, a nowhere vanishing top form on $Z$ determines a rational top form on $Y$ with zero divisor at all codimension-one points. Normality and the Gorenstein hypothesis identify this with a generator of the canonical line bundle on $Y$; its pullback has zero divisor on $Z$, proving crepancy. A nontrivial birational morphism between smooth varieties cannot be crepant (the relative canonical divisor is effective, and a nonisomorphism has an exceptional locus with nonzero Jacobian divisor). Thus it is an isomorphism when both varieties are smooth and the stated crepancy hypotheses hold.
\end{proof}

\begin{corollary}[Geometric threefold localization]\label{cor:threefold}
In the situation of Theorem~\ref{thm:window}, if $n\leq3$, the restriction functor $p$ induces $\Perf(Z)/\ker p\simeq\Db(Y)$. In particular for $n=3$ a window of five line-bundle objects suffices to recognize a geometric resolution and obtain this localization.
\end{corollary}
\begin{proof}
The theorem identifies $p(K)=Rf_*(M^{-1}\otimes K)$, up to a common shift. The morphism $f$ is projective, $Rf_*\OO_Z=\OO_Y$, and its fibers have dimension at most $n-1\leq2$ for $n\geq1$ (the zero-dimensional case is immediate). The preprint theorem of Shen--Sun \cite[Theorem 1.0.2]{SS} gives the asserted Verdier localization for $Rf_*$. Tensor and shift are equivalences, so the same holds for $p$.
\end{proof}

\subsection{Rigidity of orbit algebras}
For a smooth integral projective $n$-fold $Z$, an object $E\in\Perf(Z)$ and a line bundle $A$ define the nonnegative orbit algebra
\[
 R(E,A)=\bigoplus_{m\geq0}\Hom_Z(E,E\otimes A^m)
\]
with multiplication by composition and tensoring. All graded pieces are in cohomological degree zero.
\begin{theorem}[Orbit-algebra rigidity]\label{thm:orbit}
Suppose $R=R(E,A)$ is a finitely generated commutative graded algebra, all its associated primes have dimension $n+1$, and for $m\gg0$
\begin{equation}\label{eq:orbithyp}
 \Ext^q(E,E\otimes A^m)=0\ (q\ne0),\qquad \dim R_m=c m^n+O(m^{n-1}),\quad c>0.
\end{equation}
Then $A$ is big, $E$ is a rank-one shifted object at the generic point, and scalar multiplication gives an isomorphism of graded rings
\begin{equation}\label{eq:rigid}
 \bigoplus_{m\geq0}H^0(Z,A^m)\xrightarrow{\ \sim\ }R(E,A).
\end{equation}
\end{theorem}
\begin{proof}
Let $r=\rk E$ be the virtual rank. Riemann--Roch and \eqref{eq:orbithyp} give $c=r^2 A^n/n!$, so $r\ne0$ and $A^n>0$. The trace and scalar maps $\OO_Z\to R\mathcal Hom(E,E)\to\OO_Z$ compose to multiplication by $r$, hence split in characteristic zero. Thus $H^q(Z,A^m)=0$ for $q>0$, $m\gg0$, and Riemann--Roch gives $h^0(A^m)=A^n m^n/n!+O(m^{n-1})$. In particular $A$ is big.

Choose $d>0$ with $A^d=B(D)$ for $B$ ample and $D$ effective (Kodaira's lemma). For large $m$, Serre vanishing and global generation of the cohomology sheaves of $R\mathcal Hom(E,E)\otimes B^m$ imply that the groups $\Ext^q(E,E\otimes B^m)$ span the generic degree-$q$ endomorphism space after extension to $k(Z)$. Multiplication by the section of $mD$ yields maps into $\Ext^q(E,E\otimes A^{dm})$ with the same generic span. The vanishing for $q\ne0$ forces $E_\eta$ to be concentrated in a single degree. If it has rank $s$, its generic degree-zero endomorphism algebra is $M_s(k(Z))$. A sufficiently large common homogeneous degree of $R$ spans this algebra at the generic point. Commutativity of $R$ then forces $s=1$.

Now let $S=\bigoplus H^0(Z,A^m)$. The generic evaluation embeds $S$ into $k(Z)[z]$ after a generic trivialization of $A$. Every element of $R_m$ has a scalar generic value, and the trace divided by $r=\pm1$ gives that scalar as a global section. Thus $R_m=S_m\oplus I_m$ as vector spaces, where $I$ is the kernel of generic evaluation, a homogeneous ideal. Riemann--Roch with $r^2=1$ implies $\dim I_m=O(m^{n-1})$. If $I\ne0$, an associated prime of $I$ is an associated prime of $R$; by hypothesis $I$ has dimension $n+1$. Its Hilbert function has growth of order $m^n$ along a suitable Veronese progression, a contradiction. Hence $I=0$, and \eqref{eq:rigid} follows.
\end{proof}

\subsection{Geometric realization in dimension three}\label{sec:threegeom}
The reconstruction theorems give an ordinary NCCR with a distinguished structure-sheaf summand. In dimension three this summand permits a global choice of stability condition in the local moduli-space construction of Van den Bergh \cite{VdB}; for the broader context of NCCR existence and derived equivalences see his survey \cite{VdBsurvey}. Our use of this construction is relative over the given projective base.
\begin{theorem}[Geometric realization of the reconstructed threefold NCCR]\label{thm:global3}
Let $Y$ be a normal integral Gorenstein projective threefold over an algebraically closed field of characteristic zero. Suppose $M=\OO_Y\oplus M'$ is a coherent reflexive sheaf and $\mathscr A=\mathcal End_Y(M)$ is an NCCR on every affine open, in the sense of \cite{VdB}. Let $e$ be the idempotent of the indicated summand. Then there is a projective crepant resolution $f:Z\to Y$ and an enhanced $Y$-linear equivalence
\begin{equation}\label{eq:global3}
 \Phi:\Db(Z)\xrightarrow{\sim}\Db(Y,\mathscr A).
\end{equation}
For the right-module convention, this equivalence satisfies $(\Phi E)e\simeq Rf_*E$ and identifies $Lf^*P$ with $P\otimes_{\OO_Y}^{\mathbf L}e\mathscr A$ for $P\in\Perf(Y)$. In particular $Z$ is smooth and projective. If $Y$ is a strict Gorenstein Calabi--Yau threefold (trivial dualizing sheaf and vanishing intermediate structure-sheaf cohomology), so is $Z$.
\end{theorem}
\begin{proof}
Write $r=\rk M$. If $r=1$, the chosen summand implies $M=\OO_Y$ and the NCCR condition implies regularity, so the conclusion is immediate. Suppose $r>1$. We construct the normalized moduli problem of right $\mathscr A$-modules which are locally free of rank $r$ over the parameter scheme, have $e$-part of rank one, and are generated by that part. For a normalized family the rank-one part is trivialized. Such a family is equivalently a rank-$r$ locally free quotient of $e\mathscr A$ pulled back from $Y$, with kernel stable under the right action. Indeed the image of $e$ generates the family; its $e$-part is a quotient of $e\mathscr A e=\OO_Y$. For a nonzero generated fiber that quotient is one-dimensional. In a family the $e$-part is a direct summand, and the induced surjection from the trivial line is an isomorphism. Conversely a generated family can be normalized by tensoring with the inverse of its rank-one $e$-part. The quotient description is independent of a choice of trivialization up to the usual equivalence of stable families.

The relative Grassmannian of rank-$r$ locally free quotients of the coherent sheaf $e\mathscr A$ is projective over $Y$. On this Grassmannian, write $\mathcal K$ for the universal kernel and $\mathcal U_0$ for the locally free universal quotient, and pull back $\mathscr A$ along the structural morphism. The condition that $\mathcal K$ is stable under the action is precisely that the composite $\mathcal K\otimes\mathscr A\to e\mathscr A\to\mathcal U_0$ (with pulled-back sheaves understood) vanishes. On each affine chart trivializing $\mathcal U_0$, this is imposed by the finitely many coordinate functions of the images of generators of the coherent source. The quotient is locally free, so its defining short exact sequence remains exact on arbitrary base change; thus these equations represent the condition on families, and their ideals agree on overlaps. Denote the resulting projective moduli scheme by $W$. Over the locus where $M$ is locally free, the fiber algebra is a full matrix algebra and the normalized quotient is unique, by Morita theory. Let $Z$ be the reduced closure of this dense open section in $W$. It is integral, projective over $Y$, and birational to $Y$. The universal family restricts to a locally free sheaf $U$ of rank $r$ on $Z$, with a right $f^{-1}\mathscr A$-action and $Ue\simeq\OO_Z$.

We explain precisely the local theorem used here. Over an affine open $V=\operatorname{Spec}R$ in $Y$, use the two idempotents $e,1-e$ and dimension vector $(1,r-1)$ for $\mathscr A(V)$. With Van den Bergh's convention that every proper nonzero submodule must have positive weight, take the stability vector $(1-r,1)$. This is generic: a nonzero proper submodule has weight strictly positive if its $e$-part is zero, strictly negative if its $e$-part has dimension one. Consequently stability is equivalent to generation by the $e$-part. The dimension vector is primitive. The construction in \cite[Section 6.3, corrected arXiv version]{VdB} allows a decomposition of the reflexive module into summands with their ranks as dimension vector, not necessarily into indecomposables. Here the given decomposition $M=\OO_Y\oplus M'$ supplies exactly the two required idempotents. Taking the normalization in the universal-family construction using the rank-one component gives $Ue\simeq\OO_Z$. The normalized stable-family functor is represented by the quotient construction above: a stable family is generated by its rank-one $e$-part and becomes a quotient of $e\mathscr A$ after tensoring by the inverse of that line. More precisely, for a test scheme over $V$, a normalized family $N$ determines the quotient by sending $e$ to the section of $Ne$ corresponding to $1$. Pullback preserves this surjection. Starting with a quotient, the image of $e$ gives the inverse trivialization, and an isomorphism preserving this generator is forced on the whole module. These inverse constructions commute with every base change. Hence the representing isomorphisms agree on overlaps, including the universal quotients. Formation of the reduced closure of the dense section commutes with restriction to opens, so $Z|_V$ is the dominating component with its normalized universal family. No local choice of indecomposable reflexive modules is needed.

The geometric input is precisely Van den Bergh's local moduli theorem, not a new local existence theorem. Its dimension hypothesis \cite[Theorem 6.3.1]{VdB} holds. For a point $x$ of codimension $c\leq3$, the main component over $\operatorname{Spec}\OO_{Y,x}$ is a projective birational model of a $c$-dimensional local base. For each stratum of constant positive fiber dimension $d$, its inverse image is contained in a proper closed subset of the integral birational model. The dimension formula applied to the closure of a component dominating that stratum gives $\operatorname{codim}(\text{stratum})\geq d+1$. This estimate holds on the original threefold and after restriction to $\operatorname{Spec}\OO_{Y,x}$; a stratum of codimension $h$ meeting this local base has dimension at most $c-h$ there. The piece of the fiber product over a stratum of fiber dimension $d>0$ consequently has dimension at most $c-(d+1)+2d=c+d-1\leq c+1$, since $d\leq2$. The zero-dimensional-fiber locus contributes at most $c$. Stratification by fiber dimension gives the required bound on the full fiber product. This verifies the hypothesis also after localizing at any point. The cited theorem proves smoothness, crepancy and the equivalence on $V$ using the universal family. In particular we use its explicit fiber-product criterion, not a general assertion that an arbitrary categorical resolution of a threefold admits a commutative realization.

For clarity the local equivalences globalize by their kernels: set
\[
 \Phi(E)=Rf_*(E\otimes_{\OO_Z} U),\qquad
 \Psi(N)=f^{-1}N\otimes^{\mathbf L}_{f^{-1}\mathscr A} U^\vee,
\]
where $U^\vee=\mathcal Hom_{\OO_Z}(U,\OO_Z)$ has the left action. These are the universal-family functors from the cited local theorem, with $\Psi$ left adjoint to $\Phi$: first use tensor--Hom adjunction and $\mathcal Hom_{\OO_Z}(U^\vee,E)\simeq E\otimes U$, then the derived inverse-image/direct-image adjunction. They are defined by the global family and commute with restriction to open subsets of $Y$ and their inverse images. Their unit and counit restrict to isomorphisms on the affine cover of $Y$ and its inverse images, hence are isomorphisms globally. Boundedness and coherence are local on that cover. This proves \eqref{eq:global3}. The equivalence is $Y$-linear by the projection formula, and
\[
 (\Phi E)e=Rf_*(E\otimes Ue)=Rf_*E.
\]
For $P$ perfect, adjunction for $Lf^*$ and the exact corner functor shows that $Lf^*P$ and $P\otimes^{\mathbf L}e\mathscr A$ represent the same functor after applying the equivalence. This gives the asserted identification. Finally a crepant resolution of a normal Gorenstein variety in characteristic zero implies canonical and hence rational singularities, so $Rf_*\OO_Z=\OO_Y$ and $\omega_Z=f^*\omega_Y$. The Calabi--Yau assertions follow.
\end{proof}

\begin{corollary}[Geometric realization after polarized reconstruction]\label{cor:geomHMS3}
Over an algebraically closed field of characteristic zero, suppose $Y$ is a threefold and either the hypotheses of Theorem~\ref{thm:nccr} hold, or those of Theorem~\ref{thm:tailnccr} hold together with its additional normal Gorenstein and indecomposable Calabi--Yau hypotheses ensuring the NCCR conclusion. Then there is a smooth projective crepant resolution $f:Z\to Y$ and an enhanced equivalence identifying
\[
 \B\simeq\Db(Z),\qquad i\simeq Lf^*,\qquad p\simeq Rf_*,\qquad T\simeq (-)\otimes f^*H,
\]
where $T=H\cdot(-)$ in the first criterion and the prescribed autoequivalence in the second.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:global3} to the reconstructed algebra. The compatibility with the corner functor, perfect pullback and the $Y$-linear tensor action gives the identifications.
\end{proof}

\section{Applications to geometric and intrinsic mirror categories}\label{sec:application}
\subsection{Geometric localization}
For comparison, let $f:Z\to Y$ be a projective morphism from a smooth projective variety, with $Rf_*\OO_Z=\OO_Y$. The projection formula makes $Lf^*:\Perf(Y)\to\Perf(Z)$ fully faithful, and $p=Rf_*$ on bounded coherent complexes. The homological epimorphism in this geometric case is already due to Efimov \cite[Proposition 8.12]{Efimov}; cf. \cite[Example 6.3]{KS}. For projective birational $f$, retract density is due to Kawamata \cite[Lemma 7.4]{Kawamata}; the stronger geometric generation result is due to Mauri--Shinder \cite[Theorem 1.2]{MS}. Theorem~\ref{thm:autoind} and Corollary~\ref{cor:retractdensity} recover these localization and retract-density conclusions in their corresponding special cases. Neither assertion replaces the full geometric Bondal--Orlov localization conjecture. In dimension three the compact localization follows under the hypotheses of Shen--Sun \cite{SS}. The point of the abstract argument is that it applies without $Z$ or any geometric morphism.

\subsection{Product models and intrinsic mirror symmetry}
We return to the input \eqref{eq:embedding}, writing $Y=Y_\phi$ and $T=\phi$ after the chosen coefficient extension and regrading. To identify the twisted closed-string groups with derived natural transformations of the compact category, one needs a compatible enhanced product model. The following observation identifies the generation part of this problem, assuming the external product and graph-kernel comparisons.
\subsubsection{Generation of graphs from smoothness}

We formulate the exact enhanced product input needed here. This avoids treating a comparison theorem in a particular monotone or exact Fukaya model as a theorem for arbitrary relative compact categories. Let $\B$ be smooth proper and $n$-Calabi--Yau, with an enhanced autoequivalence $T$. Let $\mathcal D$ be a proper idempotent-complete enhanced $2n$-Calabi--Yau category and suppose there is an enhanced fully faithful external product functor
\begin{equation}\label{eq:productFF}
 J:\Perf(\B^{\mathrm{op}}\otimes_k\B)\longrightarrow\mathcal D.
\end{equation}
Only smoothness and properness of the source and the Serre shift of the ambient $\mathcal D$ are needed in this criterion.
Suppose $\mathcal D$ contains objects $\Gamma_m$ ($m\in\ZZ$), with $\Gamma_0=\Delta$, such that
\begin{itemize}
\item $\Hom_{\mathcal D}(\Delta,\Delta)=k$, and there is an object $P$ of the source of $J$ with $\RHom_{\mathcal D}(JP,\Delta)\ne0$;
\item there is an autoequivalence $U$ of $\mathcal D$ preserving the essential image of $J$, with $\Gamma_m\simeq U^m\Delta$;
\item the restricted Yoneda module $\RHom_{\mathcal D}(J(-),\Gamma_m)$ corresponds to the bimodule kernel of $T^m$. This means an enhanced, natural identification on product inputs, not just equal dimensions of the morphism groups.
\end{itemize}
The last condition can be replaced by this kernel identification for $\Delta$ and an enhanced equivariance identification of $U$ on product branes with the action of $T$ on the output of kernels. Smoothness and properness of $\B$ ensure that these graph kernels are perfect bimodules.

\begin{theorem}[Automatic graph generation in a product model]\label{thm:graphgeneration}
Under the product hypotheses above, every $\Gamma_m$ belongs to the essential image of $J$. In particular the restricted Yoneda comparison is an isomorphism
\begin{equation}\label{eq:graphcompare}
 \Hom_{\mathcal D}(\Delta,\Gamma_m[q])
 \simeq \Hom_{\operatorname{Fun}(\B,\B)}(\operatorname{Id},T^m[q])=D_m^q
\end{equation}
for every $m,q\in\ZZ$. No separate generation of all of $\mathcal D$, or of each graph by product branes, is needed.
\end{theorem}
\begin{proof}
Let $\mathcal C$ be the essential image of $J$. The category $\Perf(\B^{\mathrm{op}}\otimes\B)$ is smooth proper: these properties are preserved by taking opposites, tensor products and Morita equivalences. For $Z\in\mathcal D$, the restriction $\RHom_{\mathcal D}(J(-),Z)$ is pseudo-perfect by properness. Smoothness makes this module perfect, so it is represented by an object of $\mathcal C$. Thus the inclusion of $\mathcal C$ has a right adjoint. There is a triangle $C_Z\to Z\to N_Z\to C_Z[1]$ with $C_Z\in\mathcal C$ and $\RHom(\mathcal C,N_Z)=0$. Ambient Calabi--Yau duality gives $\RHom(N_Z,\mathcal C)=0$ as well, so the triangle splits. Consequently $\mathcal D=\mathcal C\oplus\mathcal C^\perp$ as an orthogonal direct sum. The equality $\Hom(\Delta,\Delta)=k$ implies that $\Delta$ is indecomposable. It cannot be in $\mathcal C^\perp$ because of the specified nonzero morphism from a product object. Thus $\Delta\in\mathcal C$. Invariance under $U$ gives $\Gamma_m\in\mathcal C$ for all integers $m$. The restricted Yoneda functor on $\mathcal C$ is fully faithful, by full faithfulness of $J$ and the dg Yoneda lemma. Applying the assumed identification of its values with the diagonal and graph bimodules yields \eqref{eq:graphcompare}. The restricted Yoneda functor preserves ordinary compositions between these fixed objects. Compatibility with the shifted product on the groups $\Hom(\Delta,\Gamma_m[*])$, however, also involves translating maps by $U$. Such compatibility follows if the equivariance of $U$ with the action of $T$ on kernels is provided; it is not asserted from objectwise graph-kernel identifications alone. The equivalence between perfect kernels and exact enhanced endofunctors of a smooth proper category is derived Morita theory \cite{Toen}.
\end{proof}

\begin{remark}[Precise symplectic scope]\label{rem:graphscope}
For the intended application, $\mathcal D$ is a compatible model of the Fukaya category of $X^-\times X$, $\Gamma_m$ is the appropriately graded graph of $\phi^m$, and $U$ is induced by $\operatorname{id}\times\phi$. The K\"unneth functor on product branes, the graph-to-bimodule identification by folding, and the isomorphism of fixed-point and graph Floer groups must all be available in the same coefficient, bounding-cochain and perturbation framework. The choice of graph and grading is made so that $\Hom(\Delta,\Gamma_m[q])=HF^q(X,\phi^m)$. When the usual diagonal self-Floer identification with $H^*(X;k)$ is valid, connectedness gives $\Hom(\Delta,\Delta)=k$; folding against a nonzero brane and its dual gives the required nonzero morphism. Theorem~\ref{thm:graphgeneration} is a formal reduction of the generation part of the graph comparison, not a construction of the enhanced K\"unneth or folding functors. The graph approach to twisted Hochschild groups is already present in Smith's work \cite{SmithQuadrics}, and the broader correspondence formalism is surveyed in \cite{AbouzaidBottman}. Its applicability to the precise relative setting of \cite{BH} is not established by those references alone.
\end{remark}

\begin{corollary}[What remains after an additive graph comparison]\label{cor:additivecompare}
Assume the intrinsic section embedding \eqref{eq:embedding} with the prescribed identification of the section orbit algebra $R_L=R_\phi$, a commutative standard graded domain. Suppose the graph comparison in Theorem~\ref{thm:graphgeneration} identifies the dimensions of $D_m^0$ with those of the intrinsic section ring for all $m\ge0$. Suppose also that evaluation on $L$ is surjective in weight one. For instance it suffices to verify compatibility with the degree-zero section comparison of \cite{BH} in that weight after the chosen Veronese regrading. Then the canonical inverse of evaluation supplies the multiplicative and equivariant natural transformations of Lemma~\ref{lem:gradedlift} and the central action needed by Theorem~\ref{thm:finitekoszul}. It is unnecessary to establish a separate all-weights product theorem for the geometric comparison to obtain these degree-zero algebraic maps. If additionally $HF^q(X,\phi^j)=0$ for $q<0$ and $j\ge0$ in the graded graph model, then the negative-degree condition of that lemma follows as well. The remaining descent obstruction is the single Koszul kernel $Q$ of Theorem~\ref{thm:descentkoszul}.
\end{corollary}
\begin{proof}
The additive comparison gives equality of dimensions, and the nonzero degree-one elements of the domain are regular. Corollary~\ref{cor:degreeoneeval} now gives the bijective degree-zero evaluation and Theorem~\ref{thm:evalrigidity} gives the required equivariance and centrality. The inverse evaluation is defined by the prescribed orbit maps. If one also wishes to compare it with a separately given graded algebra map, agreement on degree-one generators suffices. The last assertion follows by \eqref{eq:graphcompare}. No assertion is made here about multiplicative compatibility of the geometric comparison in other cohomological degrees.
\end{proof}

\subsection{Bounded and polarized comparison}
\begin{corollary}[Floer formulation]\label{cor:FloerTilt}
Assume the intrinsic embedding \eqref{eq:embedding} and properness. Suppose its target has a bounded Noetherian heart $\mathcal H$ such that $\phi^{-m}(L)\in\mathcal H$ for large $m$ and, for each $K\in\mathcal H$,
\begin{equation}\label{eq:amp}
 HF^q(\phi^{-m}(L),K)=0\quad(q\notin\{0,1\},\ m\gg0).
\end{equation}
Here the threshold may depend on $K$, and $H$ may be replaced by a sufficiently large power. Then
\[
 \B/\ker(p)\simeq\Db(Y).
\]
The kernel is exactly the right orthogonal to $i\Perf(Y)$, equivalently the subcategory of objects orthogonal in all degrees to the ample orbit.
\end{corollary}
\begin{proof}
By \eqref{eq:p} and Serre vanishing, for each $K$ and $m\gg0$ the group in \eqref{eq:amp} is $H^0(Y,H^q(pK)\otimes H^m)$. Its eventual vanishing is equivalent to $H^q(pK)=0$. Thus \eqref{eq:amp} is precisely the required amplitude condition. For the kernel use \eqref{eq:p} and the fact that ample powers generate $\Perf(Y)$ and detect objects of $\Db(Y)$. Apply Theorem~\ref{thm:tilt}.
\end{proof}

In the intrinsic setting, Theorem~\ref{thm:autoind} yields $\ind(\B)/\ker F\simeq\operatorname{IndCoh}(Y_\phi)$ whenever the indicated embedding and smooth proper hypotheses hold in the same coefficient and enhanced model. The compact kernel is the category of objects orthogonal to all ample translates of $L$. Its generation of the large kernel is exactly the condition in Theorem~\ref{thm:compactreduction}.

If the hypotheses of Theorem~\ref{thm:nccr} hold, the needed positive vanishing is that of $HF^q(L_a,\phi^m L_b)$ for $q>0$, where $G=\bigoplus_a L_a$ is a chosen split-generator containing $L$. If instead one uses Theorem~\ref{thm:tailnccr}, the required data are purity of the positive orbit, central multiplication on its ordinary matrix algebra and finite generation, for which Theorem~\ref{thm:finitekoszul} gives the stated finite test. Proposition~\ref{prop:finitepure} suffices for finite generation if only a finite range of pure weights is known. Neither route follows from the length-zero section comparison alone.

When a graph comparison and a bijective degree-zero evaluation are available, Theorem~\ref{thm:evalrigidity} supplies the equivariant transformations; Lemma~\ref{lem:gradedlift} and Theorem~\ref{thm:descentkoszul} then give the additional negative-degree and Koszul tests. Theorem~\ref{thm:strongtwist} shows why omitting the latter would be invalid. A compatible enhanced K\"unneth and folding construction, the grading and the actual Koszul and vanishing tests still need to be verified in the chosen Fukaya category. The results here identify sufficient conditions and an obstruction to descent; they do not assert a new compact HMS equivalence for a specific degeneration.

\begin{corollary}[Intrinsic mirror comparison under tensor monodromy]\label{cor:tensor}
Suppose a geometric HMS equivalence $\B\simeq\Perf(Z)$ is given and intertwines $\phi$ with $(-)\otimes A$, compatibly with the multiplication on the orbit algebra. Suppose the resulting Floer orbit satisfies Theorem~\ref{thm:orbit}. Then $Y=\Proj R_\phi$ is the normal section-ring model of the big line bundle $A$, birational to $Z$. If $Z$ has trivial canonical bundle and $A$ is nef, base-point-freeness gives a projective crepant birational contraction $Z\to Y$; if $A$ is ample, $Y\simeq Z$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:orbit} to the image of $L$. The full section ring of a line bundle on a normal integral variety is integrally closed, and bigness identifies the function fields. If $A$ is nef, the base-point-free theorem for a smooth variety with trivial canonical class makes $A$ semiample. The resulting map to the section-ring Proj is birational; pushing forward the rational top form as in Theorem~\ref{thm:window} proves crepancy. For an ample line bundle its section ring recovers $Z$.
\end{proof}
\begin{remark}
The tensor-monodromy hypothesis is substantive: a cohomologically unipotent autoequivalence need not be tensoring by a line bundle. We do not infer it from unipotence. For merely big $A$ the conclusion is birational identification, not a morphism or crepancy assertion. The associated-prime condition is explicit and can often be checked using Cohen--Macaulayness of a flat graded deformation; it is not automatic for Floer algebras.
\end{remark}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author assumes full responsibility for the content of the manuscript.

\end{document}